\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[width=154mm,height=231mm,hmarginratio=1:1,headheight=14pt,headsep=16pt,footskip=25pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={2-Regular Real Cyclotomic Fields and Quadratic Factors of Polynomials with Coefficients in Arithmetic Progression},
pdfauthor={Hiroaki Kakuma},pdfkeywords={irreducibility, Lucas sequences, real cyclotomic fields, signatures, elliptic curves}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{heightcor}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\U}{\mathcal U}
\newcommand{\pp}{\mathfrak p}
\newcommand{\llp}{\mathfrak l}
\newcommand{\sq}{K^{\times 2}}
\newcommand{\one}{\mathbf 1}
\newcommand{\qr}{q_4}
\newcommand{\ordp}{v_{\pp}}
\newcommand{\eps}{\varepsilon}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\N}{N}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\rank}{rank}
\allowdisplaybreaks[1]
\title[Quadratic factors and real cyclotomic fields]{$2$-regular real cyclotomic fields and\\ quadratic factors of polynomials with\\ coefficients in arithmetic progression}
\author{Hiroaki Kakuma}
\date{December 27, 2026}

\begin{document}
\begin{abstract}
Let $p\ge 11$ be a prime and let $K$ be the maximal real subfield of the $p$th cyclotomic field. Suppose that $2$ is inert in $K$ and that $K$ has odd narrow class number. We prove that a polynomial of degree $p-1$ whose coefficients form a nonconstant arithmetic progression of positive integers has no quadratic factor over $\Q$. If it is reducible, it has a simple rational root and an irreducible cofactor of degree $p-2$. The proof reduces the problem to a nonsquareness theorem for Lucas sequences with one even parameter. We construct an elliptic curve from three cyclotomic factors and repeatedly divide a point by two over $K$. At the last step we show that the square classes modulo $4$ are incompatible with the signs at the real embeddings. Two fixed triples of indices suffice. Separate arguments treat $p=5,7$. In Appendix C we use a finite descent and the spectral height theorem of OpenAI to extend the Lucas result to every prime $p\ge11$ and the polynomial result to every prime $p\ge5$.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

For positive integers $a,d$ and an integer $m\ge2$, put
\[
 A_m(X)=\sum_{j=0}^{m}(a+jd)X^{m-j}.
\]
Kakuma \cite[\S 1]{Kakuma} conjectured that every reducible $A_m$ has a rational root. Theorem~2 of \cite{Kakuma} proves irreducibility when $\gcd(a,d)=1$ and $8a>m^2d^2$. For a prime number $p$ of terms, we first determine the possible factor degrees under a condition on the real cyclotomic field. Appendix~\ref{height} removes this condition.

For an odd prime $p=2n+1$, put $\zeta=\exp(2\pi i/p)$ and $K=\Q(\zeta+\zeta^{-1})$. We assume
\begin{equation*}\tag{H}\label{H}
 2\text{ is inert in }K \quad\text{and}\quad h^+(K)\text{ is odd},
\end{equation*}
where $h^+(K)$ is the narrow class number. For this field, \eqref{H} is equivalent to $2$-regularity, as explained in Section~\ref{field}.

\begin{theorem}\label{main}
Let $p\ge 11$ be a prime satisfying \eqref{H}. For all positive integers $a,d$, the polynomial
\[
 A_{p-1}(X)=aX^{p-1}+(a+d)X^{p-2}+\cdots+\bigl(a+(p-1)d\bigr)
\]
has no factor of degree two in $\Q[X]$. It is either irreducible or the product of a simple linear factor and an irreducible factor of degree $p-2$.
\end{theorem}

For $P,Q\in\Z$ let $U_j=U_j(P,Q)$ denote the Lucas sequence of the first kind, defined by
\begin{equation}\label{rec}
 U_0=0,\qquad U_1=1,\qquad U_{j+2}=P U_{j+1}-Q U_j\quad(j\ge0).
\end{equation}

\begin{theorem}\label{luc}
Let $p\ge11$ be a prime satisfying \eqref{H}. If $P,Q$ are coprime nonzero integers and $2\mid PQ$, then $U_p(P,Q)$ is not a square in $\Z$.
\end{theorem}

The parity condition cannot be dropped. For instance, $13$ satisfies \eqref{H} and $U_{13}(1,1)=1$. The polynomial problem itself forces this condition. In Section~\ref{poly} we divide out the content of $A_{p-1}$ and show that any primitive quadratic factor $uX^2-PX+w$ with $u>0$ gives
\[
 Q=uw,\quad PQ\ne0,\quad \gcd(P,Q)=1,\quad U_p(P,Q)=d^2,\quad 2\mid PQ .
\]
Here $d$ is the common difference after normalization. The square identity comes from a divided difference at the two roots. The parity condition follows by working modulo a power of $2$. Both arguments apply also to a product of linear factors. Throughout, we count factors with multiplicity. Reversing the progression preserves all factor degrees, since the leading and constant coefficients are nonzero.

Bremner and Tzanakis studied squares and almost squares in Lucas sequences \cite{BTF,BT}. In particular, their treatment of $U_{11}$ uses three factors over a real cyclotomic field \cite[\S 3.3]{BT}. To see the difficulty in varying $p$, put $t=Q/P^2$. The equation $U_p(P,Q)=y^2$ gives a rational point on
\[
 Y^2=\prod_{i=1}^{n}\bigl(1-(2+\zeta^i+\zeta^{-i})t\bigr),
 \qquad Y=y/P^n .
\]
The smooth projective model has genus $\lfloor(n-1)/2\rfloor$, which grows with $p$.

\subsection*{Outline of the proof}
We obtain a curve of genus one for every $p$ by using just three of the $n$ factors. This requires two steps. First we show that a single choice of sign makes all $n$ factors squares in $K$. Then we choose the indices $\{1,2,4\}$ for even $P$ and $\{1,5,7\}$ for even $Q$. In either case we obtain a point on an elliptic curve
\[
 \mathcal E\colon Y^2=(X-e_i)(X-e_j)(X-e_k)
\]
over $K$. We arrange that its abscissa has negative valuation at the unique prime above $2$.

The key issue is to divide the point by two \emph{over $K$} at every stage. As long as $v_2(x)<0$, the three factors $x-e_i$ have the same square class modulo $4$ after a common rescaling. Their product is a square, so the common class is trivial. Sections~\ref{field} and~\ref{pair} show that at most two global square classes are then possible. One is totally negative. For each factor we can choose a real embedding at which that factor is the largest of the three, hence positive. This rules out the second class and supplies the three square roots needed for division by two.

In Section~\ref{half} we choose successive halves so that $v_2(x)$ increases by two at each step until it reaches $-2$. At the final division the three classes may differ. In Section~\ref{terminal} we use the fact that their sum is zero to determine all three from residue field data. Sections~\ref{evenP} and~\ref{evenQ} compare these classes with real signs and obtain the contradictions that prove Theorem~\ref{luc}. Section~\ref{close} completes the proof of Theorem~\ref{main} and gives examples.

Appendix~\ref{odd} treats odd parameters. Appendix~\ref{small} covers $p=5,7$, using a genus-two Jacobian for $p=7$. Appendix~\ref{height} extends the Lucas result to all primes $p\ge11$ and the polynomial result to all primes $p\ge5$. It uses simultaneous descent at the dyadic primes for $11\le p\le157$ and the spectral height theorem of OpenAI \cite[Theorem~3.3]{OAIheight} for $p\ge163$. The proofs of Theorems~\ref{main} and~\ref{luc} are independent of Appendix~\ref{height}.

\newpage
\section{From a quadratic factor to a Lucas square}\label{poly}

Throughout this section $p=2n+1\ge7$ is prime. We do not assume \eqref{H}. The three lemmas below control, in turn, the degrees of possible factors, the associated Lucas value and the parity of its parameters.

Dividing $a$ and $d$ by their greatest common divisor, we may suppose that $\gcd(a,d)=1$. We write $A=A_{p-1}$. In particular, $d$ denotes the common difference after this normalization.

\begin{lemma}\label{degrees}
The polynomial $A$ cannot be written as a product of two polynomials of degrees at least three over $\Q$. If $g=uX^2-PX+w\in\Z[X]$ is a primitive quadratic factor of $A$, then
\begin{equation}\label{pmod}
 d\equiv 2a\pmod p,\qquad p\nmid aduw,\qquad
 g(X)\equiv u(X^2-1)\pmod p.
\end{equation}
\end{lemma}
\begin{proof}
By Gauss's lemma we can work with primitive integral factors. Summing binomial coefficients gives
\begin{equation}\label{shift}
 A(1+Y)=\sum_{j=0}^{p-1}
 \left(a\binom p{j+1}+d\binom p{j+2}\right)Y^j ,
\end{equation}
with $\binom pi=0$ for $i>p$. Indeed, the coefficient of $dY^j$ is
\[
 \sum_{k=j}^{p-1}(p-1-k)\binom{k}{j}
 =\sum_{\ell=j+1}^{p-1}\sum_{k=j}^{\ell-1}\binom{k}{j}
 =\binom{p}{j+2}.
\]
Homogenizing before reduction accommodates the possibility $p\mid a$. We obtain
\begin{equation}\label{hom}
 Z^{p-1}A(1+Y/Z)\equiv Y^{p-2}(aY+dZ)\pmod p .
\end{equation}
For a primitive factor $B$ of degree $k$, the reduction of $Z^kB(1+Y/Z)$ is nonzero since the change of variables is invertible. It is divisible by $Y^{k-1}$ by \eqref{hom}.

Suppose $A=BC$ with both degrees at least two. Then $p$ divides both $B(1)$ and $C(1)$, whence $p^2\mid A(1)=p(a+nd)$. Thus $d\equiv2a\pmod p$ and $p\nmid ad$. By \eqref{shift},
\[
 \frac{A'(1)}p=a\frac{p-1}{2}+d\frac{(p-1)(p-2)}6
 \equiv-\frac a2+\frac d3\equiv\frac a6\not\equiv0\pmod p.
\]
If both reductions were divisible by $Y^2$, then $p$ would divide $B'(1)$ and $C'(1)$ as well, giving $p^2\mid A'(1)$. This excludes two factors of degrees at least three. If $B=g$ is quadratic, the complementary degree is $p-3\ge4$. The translated homogeneous cofactor is therefore divisible by $Y^2$ modulo $p$. Since the translated quadratic cannot also be divisible by $Y^2$, its reduction must be a nonzero scalar multiple of $Y(aY+dZ)$. Setting $Z=1$ and $Y=X-1$ proves \eqref{pmod}.
\end{proof}

\begin{lemma}\label{bridge}
Let $g=uX^2-PX+w$ be as in Lemma~\ref{degrees}, with $u>0$. Put $Q=uw$. Then
\begin{equation}\label{square}
 PQ\ne0,\qquad \gcd(P,Q)=1,\qquad U_p(P,Q)=d^2 .
\end{equation}
\end{lemma}
\begin{proof}
Write $A=gB$. The two leading coefficients of $A$ are $ub_0$ and $ub_1-Pb_0$, where $b_0,b_1$ are the two leading coefficients of $B$. They are coprime, so $\gcd(u,P)=1$. The two lowest coefficients give $\gcd(w,P)=1$ in the same way. Also $w\ne0$. If $P=0$, then $u=1$ and $w=\pm1$. By \eqref{pmod}, $g=X^2-1$, contrary to $A(1)>0$.

Let $\rho,\rho'$ be the roots of $g$. They are distinct since its discriminant is $4u^2$ modulo $p$. Put $M(X)=a(X-1)+d$. Taking second differences gives the identity
\begin{equation}\label{sparse}
 (X-1)^2 A(X)=M(X)(X^p-1)-pd(X-1)
\end{equation}
of \cite[Lemma~1]{Kakuma}. Neither root is $1$, so neither is a zero of $M$. Subtracting the two identities for $\rho^p$ and $\rho'^p$ yields
\[
 \frac{\rho^p-\rho'^p}{\rho-\rho'}
 =\frac{pd}{\rho-\rho'}\left(\frac{\rho-1}{M(\rho)}
                    -\frac{\rho'-1}{M(\rho')}\right)
 =\frac{pd^2}{M(\rho)M(\rho')}.
\]
Since $\lambda=u\rho$ and $\mu=u\rho'$ are the roots of $X^2-PX+Q$, the left side multiplied by $u^{p-1}$ equals $U_p(P,Q)$. Hence
\begin{equation}\label{cross}
 U_p D_0=pd^2u^p,\qquad
 D_0=uM(\rho)M(\rho')=u(a-d)^2-Pa(a-d)+wa^2 .
\end{equation}
To separate the two factors on the left, we need two coprimality statements. First, $U_p\equiv P^{p-1}\pmod u$ by \eqref{rec}. Since $p\mid P$ and $Q\equiv-u^2\pmod p$ by \eqref{pmod}, we also have
\[
 U_p\equiv(-Q)^n\equiv u^{p-1}\equiv1\pmod p .
\]
Thus $\gcd(U_p,pu)=1$ and \eqref{cross} gives $U_p\mid d^2$.

Conversely, $D_0\equiv a^2g(1)\pmod d$, and $g(1)$ divides $A(1)=p(a+nd)$. This last integer is coprime to $d$ because $p\nmid d$ and $\gcd(a,d)=1$. Hence $\gcd(D_0,d)=1$, so \eqref{cross} gives $d^2\mid U_p$.

For real roots the divided difference is positive since $p$ is odd. For nonreal roots $D_0=u|M(\rho)|^2>0$. Thus $U_p=d^2$ in either case.
\end{proof}

\begin{lemma}\label{parity}
Under the hypotheses of Lemma~\ref{bridge}, $d$ is odd and $PQ$ is even.
\end{lemma}
\begin{proof}
If $d$ were even, then $a$ and $u$ would be odd. Modulo $2$, the quadratic $g$ would divide $\Phi_p(X)$ and retain degree two. Its roots lie in $\F_4$, whereas every root of $\Phi_p$ in characteristic two has order $p>3$. Thus $d$ is odd.

Suppose now that $P$ and $Q$ are both odd. Then $u,w$ are odd and $g\equiv X^2+X+1\pmod2$. Choose $\epsilon=\pm1$ with $p\equiv\epsilon\pmod3$, and put
\[
 M_0=p-\epsilon,\qquad s=v_2(M_0),\qquad
 S=(\Z/2^{s+1}\Z)[X]/(g),\qquad t=X\bmod g .
\]
Since $u$ is invertible, $1,t$ form a basis over $\Z/2^{s+1}\Z$. The image of $t$ in $S/2S\simeq\F_4$ has order three. In particular $t$ and $t-1$ are units. As $3\mid M_0/2^s$, we have $t^{M_0/2^s}\equiv1\pmod{2S}$. Successive squaring raises the modulus from $2^j$ to $2^{j+1}$ for $j\ge1$. Thus $t^{M_0}=1$ in $S$ and $t^p=t^\epsilon$.

Substitute $X=t$ in \eqref{sparse} and cancel $t-1$. According as $\epsilon=1$ or $-1$, we obtain
\[
 a(t-1)=(p-1)d\qquad\text{or}\qquad (a+pd)t-(a-d)=0 .
\]
In the basis $1,t$ the first identity gives $a=0$ and then $(p-1)d=0$. The second gives $a=d=-pd$, hence $(p+1)d=0$. In both cases $2^{s+1}\mid M_0d$, contradicting $v_2(M_0d)=s$.
\end{proof}

\section{Real cyclotomic fields and signatures}\label{field}

In this section $p=2n+1$ is any prime at least $5$. We first describe the field and then give a test for \eqref{H}. We assume $p\ge11$ and \eqref{H} throughout Sections~\ref{pair}--\ref{close}.

Identify $\Gal(K/\Q)$ with $G=\F_p^\times/\{\pm1\}$ and put
\[
 r_i=\zeta^i+\zeta^{-i},\qquad r=r_1,\qquad \alpha_i=(2+r_i)^{-1}
 \quad (i\in G).
\]
Write $[i]_p$ for the representative of $i$ in $\{1,\ldots,n\}$. Division in subscripts is taken modulo $p$. The real embeddings are $\sigma_h(r_i)=r_{hi}$ for $h\in G$. In the given embedding,
\begin{equation}\label{order}
 r_i=2\cos(2\pi i/p),\qquad \alpha_i=\frac1{4\cos^2(\pi i/p)},\qquad
 \frac14<\alpha_1<\cdots<\alpha_n .
\end{equation}
The identity $\Phi_p(-1)=1$ shows that $r_i=\zeta^{-i}(1+\zeta^{2i})$ is a unit. Since $r_{i/2}^2=2+r_i$, each $\alpha_i$ is the square of a unit.

\begin{lemma}\label{prime}
Put $\varpi=2-r$ and $\pp=(\varpi)$. Then $\varpi$ is totally positive, $p\OK=\pp^n$ and $\OK/\pp=\F_p$. If $i\ne j$ in $G$, then both $r_i-r_j$ and $\alpha_i-\alpha_j$ generate $\pp$.
\end{lemma}
\begin{proof}
The norm of $\varpi=(1-\zeta)(1-\zeta^{-1})$ from $K$ is $\Phi_p(1)=p$. The prime $p$ is totally ramified in $\Q(\zeta)$, and each $1-\zeta^b$ with $p\nmid b$ is associated to $1-\zeta$. Now
\[
 r_i-r_j=\zeta^{-i}(1-\zeta^{i-j})(1-\zeta^{i+j}),\qquad
 \alpha_i-\alpha_j=\frac{r_j-r_i}{(2+r_i)(2+r_j)} .
\]
Dividing the first difference by $\varpi$ gives a unit of $\Q(\zeta)$ lying in $K$, and the denominator of the second difference is a unit.
\end{proof}

The residue degree of $2$ is the order of $[2]$ in $G$ \cite[Ch.~6]{ANT}. Thus $2$ is inert precisely when the Frobenius $\varphi=\sigma_2$ generates $G$. By the characterization of Bachmann and {\O}stv{\ae}r \cite[Proposition~10(1)]{BO}, $2$-regularity for a totally real field is equivalent to having one dyadic prime and a narrow Picard group of odd order after inverting $2$. In our field $2$ is unramified, and when it is inert the unique dyadic prime has the totally positive generator $2$. Inverting $2$ then leaves the narrow class group unchanged. This identifies the criterion with \eqref{H}.

\subsection{Signatures of units}
Let $E=\OK^\times$. For $b\in K^\times$ define
\[
 s_h(b)=\mathbf 1_{\{\sigma_h(b)<0\}},\qquad
 s(b)=(s_h(b))_{h\in G}\in\F_2^n,\qquad
 \eta(b)=\sum_{h\in G}s_h(b)\in\F_2 .
\]
In particular, $\N_{K/\Q}(u)=(-1)^{\eta(u)}$ for $u\in E$. The exact sequence
\begin{equation}\label{seq}
 E\xrightarrow{s}\F_2^n\longrightarrow\Cl^+(K)
 \longrightarrow\Cl(K)\longrightarrow1
\end{equation}
takes a prescribed signature to the narrow class of an ideal generated by an element of that signature. Weak approximation gives such an element, and the quotient of any two choices is totally positive. Writing $h_K=|\Cl(K)|$, we get
\[
 h^+(K)=h_K\,2^{n-\dim_{\F_2}s(E)} .
\]
If $h^+(K)$ is odd, it follows that $h_K$ is odd and $s(E)=\F_2^n$. In this case the unit theorem gives $\dim_{\F_2}E/E^2=n$, so
\begin{equation}\label{signiso}
 s\colon E/E^2\xrightarrow{\ \sim\ }\F_2^n .
\end{equation}

\subsection{A test using circular units}
Let $C$ be the group of real circular units, generated by $-1$ and
\[
 u_a=\frac{\zeta^a-\zeta^{-a}}{\zeta-\zeta^{-1}}
     =\zeta^{1-a}\frac{1-\zeta^{2a}}{1-\zeta^2}\quad(p\nmid a).
\]
For prime conductor we have the index formula and signature criterion \cite[Introduction and Proposition~1]{Dum}
\begin{equation}\label{index}
 [E:C]=h_K,\qquad h^+(K)\text{ odd}\quad\Longleftrightarrow\quad
 s(C)=\F_2^n .
\end{equation}
To see the equivalence in \eqref{index}, suppose first that $h^+(K)$ is odd. Then $h_K$ is odd and $s(E)=\F_2^n$. For each $u\in E$, the circular unit $u^{h_K}$ represents the class of $u$ in $E/E^2$. Conversely, if $s(C)=\F_2^n$, then $s$ is surjective on $E/E^2$ and hence bijective by the unit theorem. Thus $E=CE^2$. The finite group $E/C$ is therefore equal to its subgroup of squares and has odd order. It follows from \eqref{seq} that $h^+(K)=h_K$ is odd.

Whenever $[2]$ generates $G$, the relations $u_{2a}=r_a u_a$, $u_{-a}=-u_a$ and $u_1=1$ give
\[
 C=\langle-1,r_1,\ldots,r_n\rangle .
\]
Indeed, iterating from $u_1=1$ gives every $u_a$ up to sign, and $r_a=u_{2a}/u_a$ gives the reverse inclusion. We now obtain a test from \eqref{order} and \eqref{index}.

\begin{corollary}\label{checkH}
Suppose $[2]$ has order $n$ in $G$. Then \eqref{H} holds if and only if the matrix $(\one\mid S_p)$ has rank $n$ over $\F_2$, where
\[
 \one=(1,\ldots,1)^{\mathsf t},\qquad
 (S_p)_{ha}=\mathbf1_{\{[ah]_p>p/4\}}\quad(1\le h,a\le n).
\]
\end{corollary}

For example, the test gives the following values.
\[
 \begin{array}{c|rrrrrr}
 p&11&13&17&19&23&29\\ \hline
 n&5&6&8&9&11&14\\
 \operatorname{ord}_G([2])&5&6&4&9&11&14\\
 \rank_{\F_2}(\one\mid S_p)&5&6&7&9&11&11
 \end{array}
\]
At $p=17$ the prime $2$ splits into two primes and the generation argument above does not apply. At $p=29$ it is inert but the narrow class number is even. At $p=23$ each column of $S_p$ has weight six, so the column $s(-1)=\one$ is essential.

\section{Square classes modulo four and real signatures}\label{pair}

Assume $p\ge11$ and \eqref{H}. Proposition~\ref{global} will recover the real signs of an element from its class modulo $4$ and the parity of its valuation at $\pp$, provided all other finite valuations are even.

Let $K_2$ be the completion at $(2)$, with valuation $v_2(2)=1$, ring of integers $\OO$, unit group $\U=\OO^\times$ and residue field $\kappa=\OO/2\OO\simeq\F_{2^n}$. A bar denotes reduction modulo $2$, and $\tr$ is the trace from $\kappa$ to $\F_2$. Frobenius satisfies $\overline{\varphi(b)}=\bar b^2$ for $b\in\OO$.

\subsection{The dyadic signature}
By a \emph{square class modulo $4$} of a unit we mean its image in $\U/\bigl(\U^2(1+4\OO)\bigr)$. We identify this group with the additive group of $\kappa$ below. It is important here that a unit which is a square modulo $4$ need not be a square in $K_2$.

Put $R_i=\bar r_i$ and $R_0=0$. Since $[2]$ generates $G$, for $p\nmid i$ we have
\[
 \tr(R_i)=\sum_{k=0}^{n-1}R_{2^ki}=\sum_{j=1}^n R_j=\overline{-1}=1 .
\]
The identity $R_iR_j=R_{i+j}+R_{i-j}$ now gives
\begin{equation}\label{orth}
 \tr(R_iR_j)=\delta_{ij}\qquad(1\le i,j\le n).
\end{equation}
Thus $R_1,\ldots,R_n$ form a self-dual basis of $\kappa$ over $\F_2$.

\begin{lemma}\label{qdef}
The map
\begin{equation}\label{q}
 \qr\colon\U\longrightarrow\kappa,\qquad
 \qr(u)=\overline{\frac{u^2-\varphi(u)}{2\varphi(u)}}
\end{equation}
is a surjective homomorphism to the additive group of $\kappa$, with kernel $\U^2(1+4\OO)$.
\end{lemma}
\begin{proof}
Write $u^2/\varphi(u)=1+2A_u$. Multiplication gives $A_{uv}\equiv A_u+A_v\pmod2$. In particular squares map to zero. Moreover,
\[
 \qr(u)=0\quad\Longleftrightarrow\quad u^2\equiv\varphi(u)\pmod4
 \quad\Longleftrightarrow\quad u\equiv\varphi^{-1}(u)^2\pmod4 .
\]
This proves the kernel assertion, since $1+4\OO$ also maps to zero. Finally $\qr(1+2a)=\bar a^2$ for $a\in\OO$, and squaring is bijective on $\kappa$.
\end{proof}

For $v_2(v)=2m$ we put $\qr(v)=\qr(2^{-2m}v)$, so multiplying by a square does not change the value. Directly from \eqref{q},
\begin{equation}\label{basicq}
 \qr(-1)=1,\qquad \qr(r_a)=R_{2a}^{-1},\qquad \qr(\alpha_i)=0.
\end{equation}

\begin{remark}\label{hensel}
For $u=b^2(1+4c)$ with $b\in\U$ and $c\in\OO$, the equation $x^2=u$ reduces, on writing $x=b(1+2t)$, to $t^2+t=c$. Every possible root $x$ has this form since $\overline{x/b}=1$. The image of $z\mapsto z^2+z$ on $\kappa$ is $\ker\tr$ since the kernel has order two and $\tr$ is surjective. Hensel's lemma \cite{Hensel} therefore gives $u\in K_2^{\times2}$ if and only if $\tr(\bar c)=0$. Otherwise $Z^2+Z-c$ has separable irreducible reduction and defines the unramified quadratic extension. For instance $1+4r_1$ and $1+4(r_1+r_2)$ have the same $\qr$-value, but only the latter is a local square.
\end{remark}

\subsection{Comparison of the two pairings}
For $t\in G$ write $\epsilon(t)=[t]_p\bmod2$. We claim that
\begin{equation}\label{coord}
 s_h(r_a)=\epsilon(2ah),\qquad
 \qr(r_a)=\sum_{j=1}^n\epsilon\bigl(j/(4a)\bigr)R_j .
\end{equation}
Indeed, for $k=[ah]_p$ the representative $[2ah]_p$ is $2k$ if $k<p/4$ and $p-2k$ if $k>p/4$. The latter condition is exactly $r_{ah}<0$. For the second formula observe that
\[
 R_n\!\!\sum_{\substack{1\le j\le n\\ j\ \mathrm{odd}}} R_j
 =\sum_{\substack{1\le j\le n\\ j\ \mathrm{odd}}}
 (R_{n-j}+R_{n+1-j})=\sum_{k=1}^n R_k=1 .
\]
Here $R_0=0$ takes care of odd $n$. Since $n\equiv-1/2\pmod p$, applying $\sigma_{-4a}$ sends $R_n$ to $R_{2a}$ and yields \eqref{coord} by \eqref{basicq}.

\begin{proposition}\label{pairing}
For $u,w\in E$,
\begin{equation}\label{dot}
 \tr\bigl(\qr(u)\qr(w)\bigr)=s(u)\cdot s(w).
\end{equation}
Moreover, $\qr$ induces an isomorphism $E/E^2\longrightarrow\kappa$.
\end{proposition}
\begin{proof}
By \eqref{orth} and \eqref{coord},
\begin{align*}
 \tr\bigl(\qr(r_a)\qr(r_b)\bigr)
 &=\sum_{j=1}^n\epsilon\bigl(j/(4a)\bigr)\epsilon\bigl(j/(4b)\bigr)\\
 &=\sum_{h=1}^n\epsilon(2bh)\epsilon(2ah)=s(r_a)\cdot s(r_b),
\end{align*}
where we reindexed by $j=[8abh]_p$. Pairing with $-1$ amounts to summing the coordinates, since $\qr(-1)=\sum R_j$ and $s(-1)=\one$. The classes of $-1,r_1,\ldots,r_n$ generate $E/E^2$ by Section~\ref{field}, so bilinearity proves \eqref{dot}. If $\qr(u)=0$, then $s(u)$ is orthogonal to every signature. By \eqref{signiso}, $s(u)=0$ and $u\in E^2$. Both spaces have dimension $n$, proving the assertion.
\end{proof}

\begin{proposition}\label{global}
Let $v\in K^\times$ have even valuation at every finite prime except possibly $\pp$. Set $e=\ordp(v)\bmod2\in\{0,1\}$. Then for every $w\in E$,
\begin{align}
 \qr(v)=0&\quad\Longrightarrow\quad v\in(-\varpi)^e\sq,\label{sqglobal}\\
 \tr\bigl(\qr(v)\qr(w)\bigr)&=s(v)\cdot s(w)+e\eta(w).\label{corr}
\end{align}
In particular, if $\qr(v)=\qr(w)$ then $s(v)=s(w)+e\one$.
\end{proposition}
\begin{proof}
The fractional ideal generated by $v/(-\varpi)^e$ is a square, say $\mathfrak a^2$. The class of $\mathfrak a$ has order dividing two. Since $h_K$ is odd, $\mathfrak a$ is principal, and we may write
\[
 v=(-\varpi)^e u b^2,\qquad u\in E,\quad b\in K^\times .
\]
The element $-\varpi=r_{1/2}^2-4$ is totally negative and is a square modulo $4$. Consequently
\[
 \qr(v)=\qr(u),\qquad s(v)=s(u)+e\one .
\]
If $\qr(v)=0$, Proposition~\ref{pairing} gives $u\in E^2$ and proves \eqref{sqglobal}. Substituting $s(u)=s(v)+e\one$ into \eqref{dot} proves \eqref{corr}, since $\one\cdot s(w)=\eta(w)$. Apply \eqref{sqglobal} to $v/w$ for the last assertion.
\end{proof}

\begin{remark}\label{hilb}
The proof above is independent of Hilbert reciprocity. We record how reciprocity gives the same correction in \eqref{corr}. This relates the calculation to the two signature spaces in \cite[Propositions~4.8 and~4.13, Theorem~6.1]{DV}. For global units $u,w$ the odd local symbols are trivial. Reciprocity \cite{CFT} and \eqref{dot} give
\[
 (u,w)_2=(-1)^{s(u)\cdot s(w)}=(-1)^{\tr(\qr(u)\qr(w))}.
\]
The trace formula extends to all dyadic units. By Proposition~\ref{pairing} each can be matched with a global unit of the same $\qr$-value. If $t$ is the quotient of the two units, then $K_2(\sqrt t)/K_2$ is trivial or unramified quadratic by Remark~\ref{hensel}. In either case every dyadic unit is a norm, so $t$ pairs trivially with every dyadic unit. For $v$ as in Proposition~\ref{global}, we may replace $v$ at $2$ by the unit $2^{-v_2(v)}v$ in its square class. The only possible contribution from an odd prime is at $\pp$. Total ramification gives
\[
 \left(\frac{w\bmod\pp}{p}\right)
 \equiv w^{(p-1)/2}\equiv\N_{K/\Q}(w)=(-1)^{\eta(w)}\pmod{\pp}.
\]
Thus $(v,w)_{\pp}=(-1)^{e\eta(w)}$, as required. Alternatively, if $\qr(v)=0$, adjoining a square root of $v/(-\varpi)^e$ gives an extension unramified at all finite places. Oddness of the narrow class number then gives \eqref{sqglobal} directly by class field theory.
\end{remark}

\section{Cyclotomic factors and an elliptic curve}\label{cyc}

We now begin the proof of Theorem~\ref{luc}. Let $P,Q$ be coprime nonzero integers and suppose that $U_p(P,Q)$ is a square. We first determine the parity of the finite valuations of the cyclotomic factors. This step works for both odd and even parameters.

\begin{lemma}\label{norm}
Put $G_i=P^2-(2+r_i)Q$ and $\gamma_i=\alpha_iG_i=P^2\alpha_i-Q$. Then
\begin{equation}\label{factor}
 U_p(P,Q)=\prod_{i=1}^n G_i=\N_{K/\Q}(G_1).
\end{equation}
Every $G_i$ and every $\gamma_i$ is nonzero and has even valuation at every finite prime.
\end{lemma}
\begin{proof}
Let $\lambda,\mu$ be the roots of $Z^2-PZ+Q$. The polynomial identity
\[
 U_p=\sum_{j=0}^{p-1}\lambda^{p-1-j}\mu^j
 =\prod_{i=1}^{p-1}(\lambda-\zeta^i\mu)
\]
holds also for a repeated root. Pairing $i$ with $-i$ gives
$(\lambda+\mu)^2-(2+r_i)\lambda\mu=G_i$. Each factor is nonzero since $Q\ne0$ and $r_i\notin\Q$.

Fix a prime $\llp\ne\pp$. If $\llp\mid Q$, every $G_i$ is a unit there. Otherwise $G_i-G_j=(r_j-r_i)Q$ is a unit at $\llp$ for $i\ne j$ by Lemma~\ref{prime}. At most one factor has positive valuation, which must be even because the product is a square. At $\pp$ all valuations coincide by conjugacy, and
\[
 n\ordp(G_i)=\ordp(U_p)=n v_p(U_p).
\]
Cancelling $n$ in this equality of integers gives $\ordp(G_i)=v_p(U_p)$, which is even. Multiplying by the unit $\alpha_i$ gives the claim for $\gamma_i$.
\end{proof}

\subsection{Choosing the signs of the factors}
For the remainder of the proof of Theorem~\ref{luc}, assume $2\mid PQ$. If $Q$ is even, then in fact $8\mid Q$. Indeed, \eqref{rec} gives by induction
\[
 U_j\equiv P^{j-1}-(j-2)QP^{j-3}\pmod{Q^2}\qquad(j\ge3).
\]
For $v_2(Q)=1$ this gives $U_p\equiv3\pmod4$, and for $v_2(Q)=2$ it gives $U_p\equiv5\pmod8$. Neither is possible.

Our aim is to put all the factors in the trivial square class at once. Let $t=Q/P^2$. We can replace every $\gamma_i$ by its negative without changing any valuation. We use this freedom to make all the factors squares modulo $4$. Set
\[
 x=-(-1)^\eps t,\qquad e_i=-(-1)^\eps\alpha_i,
 \qquad P^2(x-e_i)=(-1)^\eps\gamma_i .
\]
The table specifies $\eps$ and gives the reduction in its last column.
\[
\begin{array}{lcccc}
\toprule
\text{Condition}&x&\eps&P^2(x-e_i)&\bmod\,4\OO\\
\midrule
2\mid P,\ Q\equiv3\pmod4&-t&0&\gamma_i&1\\
2\mid P,\ Q\equiv1\pmod4&t&1&-\gamma_i&1\\
2\mid Q&-t&0&\gamma_i&P^2\alpha_i\\
\bottomrule
\end{array}
\]
In each row $P^2(x-e_i)$ is a dyadic unit congruent to a square modulo $4$. Lemma~\ref{norm} and \eqref{sqglobal} with $e=0$ imply
\begin{equation}\label{first}
 x-e_i\in\sq\qquad(1\le i\le n).
\end{equation}

\subsection{A point of negative valuation}
Choose any set $I$ of three distinct elements of $G$. The next two sections apply to every such $I$. We specialize it only in Sections~\ref{evenP} and~\ref{evenQ}. Define
\begin{equation}\label{E}
 f(X)=\prod_{i\in I}(X-e_i),\qquad \mathcal E\colon Y^2=f(X).
\end{equation}
By Lemma~\ref{prime} the roots are distinct, and \eqref{first} gives a point $(x,y)\in\mathcal E(K)$. We use the point at infinity as the identity.

The next step requires a point whose abscissa has negative dyadic valuation. For even $P$ the point just constructed already has this property. For even $Q$ its abscissa is close to zero, and we use a second point above zero to obtain the required point. In both cases we keep track of the leading residue, since it determines the equations at the last division by two.

\begin{lemma}\label{move}
There is an $x_0\in K$ satisfying
\begin{equation}\label{start}
 f(x_0)\in\sq,\qquad v_2(x_0)=-2m<0,\qquad
 \overline{2^{2m}x_0}=c^{-2},
\end{equation}
where $m$ is a positive integer and $c\in\kappa^\times$ is determined by
\[
 \begin{array}{c|cc}
 &m&c^2\\ \hline
 2\mid P & v_2(P) & 1\\
 2\mid Q & v_2(Q)-1 & \displaystyle\prod_{i\in I}R_i .
 \end{array}
\]
\end{lemma}
\begin{proof}
For even $P$ take $x_0=x$. The rational dyadic unit $2^{2m}x$ has residue one.

For even $Q$ we have $x=-Q/P^2$, $k=v_2(x)=v_2(Q)\ge3$ and $e_i=-\alpha_i$. Use the point at $X=0$ given by
\[
 y_*=\prod_{i\in I}r_{i/2}^{-1},\qquad y_*^2=f(0).
\]
Both $y$ and $y_*$ are dyadic units, and
\[
 (y/y_*)^2=\prod_{i\in I}(1+x/\alpha_i)\equiv1\pmod8.
\]
Writing $y/y_*=1+2b$ gives $\bar b^2+\bar b=0$. Hence $y/y_*\equiv\pm1\pmod4$. Choose the sign of $y$ so that $y\equiv y_*\pmod4$, which gives $v_2(y+y_*)=1$.

The line through $(0,-y_*)$ and $(x,y)$ has slope $\ell=(y+y_*)/x$. Its third intersection with $\mathcal E$ has abscissa
\[
 x_0=\ell^2-\sum_{i\in I}\alpha_i-x,\qquad
 f(x_0)=(\ell x_0-y_*)^2 .
\]
Only $\ell^2$ has negative valuation in the expression for $x_0$. Thus $v_2(x_0)=2-2k$ and $x_0\ne e_i$. As $x/2^k$ is a rational dyadic unit,
\[
 \overline{2^{k-1}\ell}=\overline{\frac{(y+y_*)/2}{x/2^k}}=\bar y_*,
 \qquad \overline{2^{2k-2}x_0}=\bar y_*^2=\prod_{i\in I}R_i^{-1}.
\]
This proves \eqref{start}.
\end{proof}

\section{Repeated division by two over the real cyclotomic field}\label{half}

Fix the curve \eqref{E}. For a point $D=(x,y)\in\mathcal E(K)$ with $v_2(x)=-2m<0$, call $m$ its \emph{depth} and define $c\in\kappa^\times$ by $\overline{2^{2m}x}=c^{-2}$. These quantities have a simple interpretation at infinity. We have $v_2(y)=-3m$, and the local parameter $s=-x/y$ at infinity satisfies
\[
 v_2(s)=m,\qquad xs^2=\prod_{i\in I}(1-e_i/x)^{-1}\equiv1\pmod2,
 \qquad \overline{s/2^m}=c .
\]
A half of $D$ means a point $D'$ with $2D'=D$. We will obtain such a point from three square roots of $x-e_i$ in $K$. Although \eqref{first} supplies these roots for the original point, it says nothing about subsequent points. The next lemma recovers the roots at every positive depth, including for the point obtained by the secant construction of Lemma~\ref{move}.

\begin{lemma}\label{recover}
Let $x\in K$ and $f(x)\in\sq$. For each $i\in I$, the element $x-e_i$ has even valuation at all finite primes other than $\pp$. If $v_2(x)=-2m<0$, then $x-e_i\in\sq$ for all $i\in I$.
\end{lemma}
\begin{proof}
Fix $\llp\ne\pp$. If $v_{\llp}(x)<0$, then all three factors have valuation $v_{\llp}(x)$ because each $e_i$ is a unit. As $3v_{\llp}(x)$ is even, so is $v_{\llp}(x)$. Otherwise at most one factor has positive valuation, since every difference $e_i-e_j$ is a unit at $\llp$. The first assertion follows.

Suppose $v_2(x)=-2m<0$. The three units $2^{2m}(x-e_i)$ are congruent to $2^{2m}x$ modulo $4$, even when $m=1$. Hence the three values $\qr(x-e_i)$ coincide. Their sum is $\qr(f(x))=0$. As the characteristic is two, the common value is zero. By \eqref{sqglobal},
\[
 x-e_i\in\sq\ \ \text{or}\ \ x-e_i\in-\varpi\sq.
\]
Every element of the second class is totally negative.

Fix $i\in I$. To exclude that class it suffices to find \emph{one} real embedding at which $x-e_i$ is positive. Choose $h\in G$ by
\[
 [hi]_p=n \quad\text{if }\eps=0,\qquad
 [hi]_p=1 \quad\text{if }\eps=1 .
\]
By \eqref{order}, $\sigma_h(e_i)$ is then the least of all its conjugates. Subtracting from the common value $\sigma_h(x)$ gives
\[
 \sigma_h(x-e_i)=\max_{j\in I}\sigma_h(x-e_j)>0 .
\]
The inequality holds because the three factors have positive product. The embedding may depend on $i$. In particular, we need neither $x\in\Q$ nor invariance of $I$ under $\sigma_h$.
\end{proof}

\subsection{The halves of a point}
For a point $D=(x,y)$ of positive depth, use Lemma~\ref{recover} to choose $\xi_i\in K$ with $\xi_i^2=x-e_i$ and $\prod_i\xi_i=-y$. Let $s_1,s_2,s_3$ be the elementary symmetric functions of these three square roots. The identity
\[
 f(x+V)-(s_3-s_1V)^2=V(V-s_2)^2
\]
shows that the line $Y=s_3-s_1V$ passes through $-D$ and is tangent at $(x+s_2,s_3-s_1s_2)$. Thus this point is a half of $D$ over $K$, in agreement with \cite[\S 2]{BZ}. Its abscissa $x'$ satisfies
\begin{align}
 x'&=x+s_2,\qquad
 \Delta_i=x'-e_i=(\xi_i+\xi_j)(\xi_i+\xi_k)
 \quad(\{i,j,k\}=I),\label{halving}\\
 f(x')&=\prod_i\Delta_i
 =\left(\prod_{\{i,j\}\subset I}(\xi_i+\xi_j)\right)^2\in\sq.\label{prod}
\end{align}
None of the sums vanishes since the $\xi_i^2$ are distinct. Reversing all three signs changes the sign of $s_3$ and leaves $s_2$ fixed. Thus we can choose the signs to control $x'$ first and impose $s_3=-y$ afterwards.

\begin{proposition}\label{iteration}
If a point as in \eqref{start} has $m\ge2$, it has a half over $K$ of depth $m-1$ with the same $c$. In particular we can reach depth one while preserving $c$.
\end{proposition}
\begin{proof}
By Lemma~\ref{recover} the roots $\xi_i$ exist in $K$. Set $t_i=2^m\xi_i$. Then $\bar t_i=c^{-1}$ and
\[
 (t_i-t_j)(t_i+t_j)=2^{2m}(e_j-e_i).
\]
Both factors on the left have positive valuation, their product has valuation $2m$, and their difference has valuation one. Thus their valuations are $1$ and $2m-1$ in some order. For $m\ge2$ exactly one of $t_i-t_j$ and $t_i+t_j$ vanishes modulo $4$. Fix the sign of one $t_i$ and choose the other two signs independently to make both $t_j$ and $t_k$ congruent to $t_i$ modulo $4$. All three now agree modulo $4$. Then
\[
 2^{m-1}(\xi_i+\xi_j)=(t_i+t_j)/2\equiv t_i\pmod2
\]
for every pair. Equation~\eqref{halving} gives
$\overline{2^{2(m-1)}\Delta_i}=c^{-2}$. Since $e_i$ is integral, the same holds for $x'=\Delta_i+e_i$. This gives $v_2(x')=-2(m-1)$, and \eqref{prod} permits the process to continue.
\end{proof}

\section{The last division by two}\label{terminal}

We have reached depth one, so $v_2(x)=-2$ and $\overline{4x}=c^{-2}$. Lemma~\ref{recover} still gives all three roots $\xi_i$ in $K$. This time, for $t_i=2\xi_i$, the valuations of $t_i-t_j$ and $t_i+t_j$ are positive and add up to two. Both are therefore one, whatever signs we choose. It follows that $\xi_i\pm\xi_j$ and the three $\Delta_i$ are dyadic units, while $x'$ is integral at $2$.

Thus the congruence argument of Lemma~\ref{recover} no longer applies to $x'$. We use the remaining freedom in the signs of the $\xi_i$ to select the residues of the factors. We then recover their classes modulo $4$ from the fact that their product is a square. Write
\[
 a_i=\bar\alpha_i=R_i^{-1},\quad z=\bar x',\quad
 w_i=\bar\Delta_i=z+a_i,\quad
 L_i=c\,\overline{\xi_j+\xi_k}\qquad(\{i,j,k\}=I).
\]

\begin{proposition}\label{ASprop}
The residues satisfy
\begin{align}
 L_i^2+L_i&=c^2(a_j+a_k),\qquad \sum_{i\in I}L_i=1,\label{AS}\\
 w_i&=L_jL_k/c^2 .\label{wi}
\end{align}
For the fixed point $D$ of depth one, all four solutions of \eqref{AS} in $\kappa$ arise from choices of signs of its three square roots in $K$.
\end{proposition}
\begin{proof}
Since $\overline{2\xi_k}=c^{-1}$, we have $c\,\overline{\xi_j-\xi_k}=L_i+1$. Multiplication by $L_i$ gives $c^2\overline{e_k-e_j}=c^2(a_j+a_k)$. Also $\sum_i L_i=c\,\overline{2\sum_i\xi_i}=1$, and \eqref{wi} follows from \eqref{halving}.

Fix one triple obtained from these global square roots. For each $i$ the only other root of the corresponding quadratic is $L_i+1$. To preserve the sum we may change either zero or two coordinates. Changing the sign of $\xi_i$ adds $c\,\overline{2\xi_i}=1$ to both $L_j$ and $L_k$ and fixes $L_i$. These three changes and the original choice give all four triples. Simultaneously reversing all signs preserves the residues and allows us to require $\prod_i\xi_i=-y$.
\end{proof}

Ordinarily the residue $w_i$ does not determine $\qr(\Delta_i)$. Here all three factors contain the same unknown $x'$, so a single equation will determine the missing information.

\begin{proposition}\label{Bprop}
Each $\Delta_i$ has even valuation away from $\pp$ at all finite primes, and
\begin{equation}\label{Bi}
 B_i:=\qr(\Delta_i)=(1+L_i)\frac{z}{w_i}+\eps(1+L_i)^2 .
\end{equation}
\end{proposition}
\begin{proof}
The valuation assertion follows from \eqref{prod} and Lemma~\ref{recover}. To recover the class modulo $4$ from the residues, put
\[
 \tau=\overline{(x'^2-\varphi(x'))/2}.
\]
Expand \eqref{q} for $\Delta_i=x'+(-1)^\eps\alpha_i$. The term involving only $\alpha_i$ contributes $\eps a_i^2$ after division by two and reduction, since $\alpha_i^2\equiv\varphi(\alpha_i)\pmod4$ and $1-(-1)^\eps=2\eps$. As $\overline{\varphi(\Delta_i)}=w_i^2$, we obtain
\begin{equation}\label{tau}
 w_i^2 B_i=\tau+za_i+\eps a_i^2
          =\tau+(1+\eps)z^2+zw_i+\eps w_i^2 .
\end{equation}
Let $H=\sum_i w_i^{-1}$. By \eqref{AS} and \eqref{wi},
\[
 H=\frac{c^2}{\prod_i L_i}\ne0,\qquad \frac1{Hw_i}=L_i .
\]
The product in \eqref{prod} is a square, so $\sum_i B_i=0$. Dividing \eqref{tau} by $w_i^2$ and summing, we obtain
\[
 0=\bigl(\tau+(1+\eps)z^2\bigr)H^2+zH+\eps .
\]
Eliminating $\tau$ from \eqref{tau} gives
$B_i=(zH+\eps)L_i^2+z/w_i+\eps$. Since $HL_i=1/w_i$, this is \eqref{Bi}.
\end{proof}

\section{The case of even \texorpdfstring{$P$}{P}}\label{evenP}

Suppose $2\mid P$. Our strategy is to match a single $\Delta_i$ with a global unit having the same $\qr$-value. By Proposition~\ref{global}, their quotient must have constant sign. We will find two embeddings at which $\Delta_i$ is positive but the unit changes sign.

Take $I=\{1,2,4\}$. By Lemma~\ref{move} and Proposition~\ref{iteration}, $c=1$ at depth one. Put $T=R_1$ and $b=T^{-1}$. Since $a_1,a_2,a_4$ are $b,b^2,b^4$, respectively, a solution of \eqref{AS} is
\[
 (L_1,L_2,L_4)=(b^2,b+b^2,1+b).
\]
Proposition~\ref{ASprop} realizes this choice, and \eqref{wi} gives $z=b+(b+b^2)(1+b)=b^3$.

The element $1+r=\zeta^{-1}(1-\zeta^3)/(1-\zeta)$ is a unit. Using $\varphi(r)=r^2-2$ gives
\[
 \qr(1+r)=\overline{\frac{(1+r)^2-(r^2-1)}{2(r^2-1)}}
         =\frac1{1+T}=\frac b{1+b}.
\]
In particular $T\ne0,1$. Since $\qr(r)=b^2$ and $\qr(r_2)=b^4$, formula~\eqref{Bi} gives
\begin{align}
 \eps=0:\quad B_2
 &=\frac{(1+b+b^2)b^3}{b^3+b^2}
   =b^2+\frac b{1+b}=\qr\bigl(r(1+r)\bigr),\label{BP0}\\
 \eps=1:\quad B_1
 &=\frac{(1+b^2)b^3}{b^3+b}+(1+b^2)^2
   =1+b^2+b^4=\qr(-rr_2).\label{BP1}
\end{align}

\begin{proposition}\label{Pdone}
Under \eqref{H}, a square $U_p(P,Q)$ as in Theorem~\ref{luc} is impossible when $P$ is even.
\end{proposition}
\begin{proof}
Proposition~\ref{Bprop} supplies the valuation hypothesis of Proposition~\ref{global}, so the constant-sign criterion applies to \eqref{BP0} and \eqref{BP1}. Write $R=r_h$ for the real number $\sigma_h(r)$.

If $\eps=0$, then $\Delta_i=x'+\alpha_i$. For $p/6<h<p/3$ we have $-1<R<1$. Hence $r_{2h}=R^2-2<-1$, and
\[
 r_{2h}-r_h=(R-2)(R+1)<0,\qquad
 r_{4h}-r_{2h}=(r_{2h}-2)(r_{2h}+1)>0 .
\]
Thus $\sigma_h(\Delta_2)$ is the largest of the three factors. It is positive because their product is a nonzero square. The unit $r(1+r)$ has image $R(1+R)$, positive for $h<p/4$ and negative for $h>p/4$ in this interval.

If $\eps=1$, then $\Delta_i=x'-\alpha_i$. For $0<h<p/5$ we have $[2h]_p>h$ and $[4h]_p>h$, so $\sigma_h(\alpha_1)$ is the least of the three conjugates. Hence $\sigma_h(\Delta_1)>0$. But the image $-r_hr_{2h}$ of the unit in \eqref{BP1} changes sign at $h=p/8$.

All four open intervals obtained by these subdivisions contain an integer. For $p\ge17$ the shortest length is $3p/40>1$. In increasing order within each case, we may take $(2,3)$ and $(1,2)$ for $p=11$, and $(3,4)$ and $(1,2)$ for $p=13$. This proves the required contradiction.
\end{proof}

\section{The case of even \texorpdfstring{$Q$}{Q}}\label{evenQ}

Suppose $2\mid Q$. Here we use two factors together. At a real embedding we know which of the three factors is largest, but we do not know the signs of the other two. We choose pairs of units so that these two unknown signs cancel. The resulting equations have just two unknowns, the parities of two valuations at $\pp$.

Take $I=\{1,5,7\}$ and $\eps=0$. These indices are distinct in $G$ for every prime $p\ge11$. Now $c^2=R_1R_5R_7$, so the right side of the first equation in \eqref{AS} is $R_i(R_j+R_k)$. Put
\[
 T=R_1,\qquad D=T^2+T+1,\qquad F=T^3+T^2+1 .
\]
The recurrence $r_{j+1}=r r_j-r_{j-1}$ yields
\[
 R_3=T^3+T,\qquad R_5=T^5+T^3+T=TD^2,\qquad
 R_7=T^7+T^5+T=TF^2 .
\]
The elements $T,D,F,1+T$ are all nonzero by the unit identities above.

\begin{lemma}\label{Qcalc}
We may choose
\begin{equation}\label{LQ}
 (L_1,L_5,L_7)=(T^4,T^6,1+T^4+T^6).
\end{equation}
For this choice we have
\begin{equation}\label{BQ}
 B_5=\frac{(1+T)^4D^2}{T^2},\qquad
 B_7=\frac{(1+T)^4F^2}{T^4}.
\end{equation}
\end{lemma}
\begin{proof}
The identities
\[
 R_1(R_5+R_7)=T^8+T^4,\qquad R_5(R_1+R_7)=T^{12}+T^6
\]
give the first two equations of \eqref{AS}. The third follows on adding them and using $\sum L_i=1$. By Proposition~\ref{ASprop} the choice is realized over $K$. Since $L_7=F^2$ and $c^2=T^3D^2F^2$, \eqref{wi} yields
\[
 z=\frac1T+\frac{T^3}{D^2}=\frac{T^2+1}{TD^2},\qquad
 w_5=\frac T{D^2},\qquad w_7=\frac{T^7}{D^2F^2}.
\]
Using $1+L_5=(1+T)^2D^2$ and $1+L_7=T^4(1+T)^2$ in \eqref{Bi} gives \eqref{BQ}.
\end{proof}

\subsection{Cancellation at the real places}
We shall exhibit three pairs of units $u,v$ satisfying
\begin{equation}\label{signcancel}
 s(\Delta_5)\cdot s(u)+s(\Delta_7)\cdot s(v)=0 .
\end{equation}
Fix a real embedding $\sigma_h$. The largest factor is positive and the other two have the same sign because $\Delta_1\Delta_5\Delta_7$ is a nonzero square. For instance, if $\Delta_1$ is largest, then $s_h(\Delta_5)=s_h(\Delta_7)$ and the contribution at $h$ is
\[
 s_h(\Delta_5)\bigl(s_h(u)+s_h(v)\bigr)=s_h(\Delta_5)s_h(uv).
\]
Thus $uv>0$ suffices at this embedding. If $\Delta_5$ is largest only the term involving $v$ remains, and if $\Delta_7$ is largest only the term involving $u$ remains.

To determine the largest factor at $\sigma_h$, write $R=r_h$ and $M=R(R^2-1)(R^2-4)$. The recurrence for $r_j$ gives
\[
 r_{5h}-r_h=M,\quad r_{7h}-r_h=M(R^2-2),\quad
 r_{7h}-r_{5h}=M(R^2-3).
\]
The largest $\sigma_h(\Delta_i)$ corresponds to the smallest $r_{ih}$. Comparing the three differences gives the following table, in which inequalities are evaluated at $\sigma_h$.
\begin{equation}\label{realregions}
 \begin{array}{clc}
 \toprule
 \text{Largest factor}&\text{Range of }R&\text{Sufficient condition}\\
 \midrule
 \Delta_1&(-2,-\sqrt2)&uv>0\\
 \Delta_5&(-1,0)\ \cup\ (1,\sqrt3)&v>0\\
 \Delta_7&(-\sqrt2,-1)\ \cup\ (0,1)\ \cup\ (\sqrt3,2)&u>0\\
 \bottomrule
 \end{array}
\end{equation}
None of the endpoints occurs, since $-2<R<2$ and the three conjugates are distinct.

We choose the unit pairs with two calculations in mind. At the real places we impose the sufficient conditions in the last column of \eqref{realregions}. At the dyadic place we want the factors of $B_5$ and $B_7$ in \eqref{BQ} to cancel all denominators in $B_5\qr(u)+B_7\qr(v)$ except powers of $T$. The next lemma treats the signs. Section~\ref{traces} verifies the cancellations.

\begin{lemma}\label{unitpairs}
Put
\[
 \delta=r(r-1),\quad \lambda=(r-1)(r_2-1),\quad
 \mu=1-r_2,\quad \omega=\delta(r^2-r-1).
\]
Each of the following pairs of units satisfies \eqref{signcancel}.
\begin{equation}\label{pairs}
 (1,\delta),\qquad(\lambda,\mu),\qquad(\omega,1).
\end{equation}
If $\nu=n\bmod2$ and $\beta=\eta(r)$, then
\begin{equation}\label{eta}
 (\eta(\delta),\eta(\lambda),\eta(\mu),\eta(\omega))=(\beta,0,\nu,\beta).
\end{equation}
\end{lemma}
\begin{proof}
The product formula $r_a r_b=r_{a+b}+r_{a-b}$ gives
\[
 r-1=\frac{r_{3/2}}{r_{1/2}},\qquad
 r^2-r-1=\frac{r_{5/2}}{r_{1/2}} .
\]
Both are quotients of conjugate units and have norm one. The same holds for $r_2-1$ by conjugacy. Hence $\eta(\delta)=\eta(\omega)=\eta(r)$, $\eta(\lambda)=0$ and $\eta(\mu)=\eta(-1)=\nu$, as claimed in \eqref{eta}.

On the first row of \eqref{realregions}, $\delta,\omega>0$ and
$\lambda\mu=-(R-1)(R^2-3)^2>0$. On the second row $\delta>0$ and $\mu=3-R^2>0$. On the third row $\lambda=(R-1)(R^2-3)>0$. Also $R(R-1)$ and $R^2-R-1$ have signs $+,-,+$ on the three successive intervals of that row, so $\omega>0$. This proves \eqref{signcancel} term by term.
\end{proof}

Write $d_i=\ordp(\Delta_i)\bmod2$. Apply \eqref{corr} to $(\Delta_5,u)$ and $(\Delta_7,v)$ and add. By \eqref{signcancel} each pair in \eqref{pairs} gives
\begin{equation}\label{obstruction}
 \tr\bigl(B_5\qr(u)+B_7\qr(v)\bigr)=d_5\eta(u)+d_7\eta(v).
\end{equation}
We fixed the half in \eqref{LQ} before choosing any of the pairs $(u,v)$. Thus the same two unknowns $d_5,d_7$ occur in all three equations.

\subsection{Evaluation of the traces}\label{traces}
For $g\in\Z[X]$ such that $g(r)$ is a unit, \eqref{q} gives
\begin{equation}\label{polq}
 \qr(g(r))=\frac{\overline{\bigl(g(r)^2-g(r^2-2)\bigr)/2}}{\bar g(T)^2}.
\end{equation}
In the numerator one divides by two before reducing. For example, for $g(X)=X^2-X-1$ the numerator before reduction is $-r^3+2r^2+r-2$. Using also $\qr(\varphi(u))=\qr(u)^2$, we find
\begin{align*}
 \qr(r)&=T^{-2},& \qr(r-1)&=\frac{T}{(T+1)^2},\\
 \qr(r_2-1)&=\frac{T^2}{(T+1)^4},&
 \qr(r^2-r-1)&=\frac{T^3+T}{D^2}.
\end{align*}
By additivity on products,
\begin{align}
 \qr(\delta)&=\frac{F}{T^2(T+1)^2},&
 \qr(\lambda)&=\frac{TD}{(T+1)^4},\notag\\
 \qr(\mu)&=\frac{D^2}{(T+1)^4},&
 \qr(\omega)&=\frac{T^6+T^5+1}{T^2(T+1)^2D^2}.\label{unitq}
\end{align}
Let $W_1,W_2,W_3$ be the expressions inside the trace in \eqref{obstruction}, in the order of \eqref{pairs}. Substituting \eqref{BQ} and \eqref{unitq} cancels every denominator except powers of $T$, giving
\begin{align*}
 W_1&=\frac{(T+1)^2F^3}{T^6}\\
    &=T^5+T^4+T^2+T+1+T^{-1}+T^{-3}+T^{-6},\\
 W_2&=\frac{D^3}{T}+\frac{F^2D^2}{T^4}\\
    &=T^6+T^5+T^4+T^2+1+T^{-1}+T^{-2}+T^{-4},\\
 W_3&=\frac{(T+1)^2(T^6+T^5+1)}{T^4}\\
    &=T^4+T^3+T^2+T+T^{-2}+T^{-4}.
\end{align*}

\begin{proposition}\label{Qdone}
Under \eqref{H}, a square $U_p(P,Q)$ as in Theorem~\ref{luc} is impossible when $Q$ is even.
\end{proposition}
\begin{proof}
We have $\tr(T)=1$ and $\tr(1)=\nu$. Since $T^3=R_3+R_1$ and $T^5=R_5+R_3$, both have trace zero. Moreover,
\[
 \tr(T^{-1})=\tr(T^{-2})
 =\tr\bigl(\qr(r)\qr(-1)\bigr)=s(r)\cdot\one=\beta
\]
by \eqref{dot}. Invariance under squaring gives all remaining traces, including $\tr(T^{-3}+T^{-6})=0$. Thus \eqref{eta} and \eqref{obstruction} become
\begin{equation}\label{contradiction}
 \begin{aligned}
 1+\nu+\beta&=\beta d_7,\\
 \nu+\beta&=\nu d_7,\\
 1&=\beta d_5 .
 \end{aligned}
\end{equation}
The last equation forces $\beta=1$. With this value, the first gives $d_7=\nu$, and the second gives $\nu+1=\nu^2$. This is impossible since $\nu^2=\nu$ in $\F_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{luc}]
Exactly one of $P,Q$ is even. Propositions~\ref{Pdone} and~\ref{Qdone} cover the two possibilities.
\end{proof}

\section{Factorization and examples}\label{close}

\begin{proof}[Proof of Theorem~\ref{main}]
After dividing out the content, any quadratic factor would give coprime nonzero $P,Q$ with $U_p(P,Q)=d^2$ and $2\mid PQ$ by Lemmas~\ref{bridge} and~\ref{parity}. This contradicts Theorem~\ref{luc}. Two linear factors, even if equal, would give a quadratic factor. Thus there is at most one linear factor, counted with multiplicity. Two irreducible factors of degrees at least three would give a factorization excluded by Lemma~\ref{degrees}. The assertion follows since $\deg A_{p-1}=p-1$.
\end{proof}

\begin{corollary}\label{rational}
Under the hypotheses of Theorem~\ref{main}, $A_{p-1}$ is reducible over $\Q$ if and only if there exists $h\in\Q_{>0}$ such that
\begin{equation}\label{ratform}
 \frac ad=\frac1{1+h}-\frac p{1+h^p}.
\end{equation}
Such an $h$ is unique when it exists, and $A_{p-1}(X)/(X+h)$ is irreducible.
\end{corollary}
\begin{proof}
All real roots are negative because all coefficients are positive. Substituting $X=-h$ in \eqref{sparse} gives
\[
 (1+h)^2 A_{p-1}(-h)=\{a(1+h)-d\}(1+h^p)+pd(1+h).
\]
Hence \eqref{ratform} is equivalent to $A_{p-1}(-h)=0$, and Theorem~\ref{main} gives the result.
\end{proof}

\subsection{Examples of both factorization types}
Fix a prime $p$ as in Theorem~\ref{main}. If $a=1$ and $d=p$, then \eqref{shift} shows that $A_{p-1}(1+Y)$ is Eisenstein at $p$. Taking $h=2$ in \eqref{ratform} gives $a=2^p+1-3p$ and $d=3(2^p+1)$. For $p=11$, removing the content yields $(a,d)=(224,683)$ and
\[
 \begin{aligned}
 A_{10}(X)=(X+2)\bigl(&224X^9+459X^8+672X^7+929X^6+1098X^5\\
                    &{}+1443X^4+1436X^3+2133X^2+1422X+3527\bigr).
 \end{aligned}
\]
The factor of degree nine is irreducible.

\subsection{The two obstructions at \texorpdfstring{$p=11$}{p=11}}\label{examples}
For $p=11$ the successive powers of $[2]$ run through $1,2,4,3,5$. We write elements of $\kappa$ in the ordered basis $R_1,\ldots,R_5$, listing coefficients from left to right. Here $1$ has coordinates $11111$. Formula~\eqref{coord} gives
\[
\begin{array}{ccc}
\toprule
 a&s(r_a)&\qr(r_a)\\ \midrule
 1&00111&11010\\
 2&01110&01110\\
 3&11001&10101\\
 4&11010&00111\\
 5&10101&11001\\
\bottomrule
\end{array}
\]
The signature matrix has determinant $3$ over $\Z$, verifying \eqref{H}.

\emph{Even $P$.} When $\eps=0$, the triples $([h]_{11},[2h]_{11},[4h]_{11})$ are $(2,4,3)$ and $(3,5,1)$ at $h=2,3$. Thus $\Delta_2$ is positive at both embeddings, whereas $r(1+r)$ changes sign. When $\eps=1$, take $h=1,2$. The corresponding triples are $(1,2,4)$ and $(2,4,3)$. The first entry is the smallest in each, so $\Delta_1$ is positive at both embeddings. This time $-rr_2$ is negative at the first embedding and positive at the second.

\emph{Even $Q$.} The rule $R_iR_j=R_{i+j}+R_{i-j}$ gives $c^2=R_1R_5R_7=11100$. From \eqref{LQ} we get $z=10110$ and
\[
 \begin{array}{cccccc}
 \toprule
 i&a_i&L_i&w_i&(1+L_i)z&B_i\\ \midrule
 1&11001&00010&01111&00101&00011\\
 5&10101&01001&00011&01101&01110\\
 7&01110&10100&11000&01000&01101\\
 \bottomrule
 \end{array}
\]
The coordinates of $\qr(\delta),\qr(\lambda),\qr(\mu),\qr(\omega)$ are $00100,10001,10000,01000$, respectively. By self-duality the three equations in \eqref{obstruction} read
\[
 \begin{aligned}
 01101\cdot00100&=1=d_7,\\
 01110\cdot10001+01101\cdot10000&=0=d_7,\\
 01110\cdot01000&=1=d_5.
 \end{aligned}
\]
Here the first two equations already contradict each other. For $p=13$ we have $(\nu,\beta)=(0,1)$, so the second equation of \eqref{contradiction} is impossible. For $p=23$ we have $(\nu,\beta)=(1,0)$, and $d_7=1$ satisfies the first two equations. The third pair of units is needed in this case.

\begin{remark}
Inertness ensures that the signs chosen to divide a point by two need to meet conditions at only one dyadic place. It also makes the trace in \eqref{orth} a sum over all conjugates. Oddness of $h^+(K)$ both eliminates $2$-torsion in $\Cl(K)$ and ensures that signatures distinguish unit square classes. The proof uses no rank computations for the elliptic curves in \eqref{E} and makes no assertion about the infinitude of primes satisfying \eqref{H}.
\end{remark}

\clearpage
\appendix
\section{Odd parameters in the Lucas sequence}\label{odd}

\begin{proposition}\label{oddprop}
Suppose that $p\ge11$ satisfies \eqref{H} and that $P,Q$ are coprime nonzero integers. If $U_p(P,Q)$ is a square, then both parameters are odd and
\[
 p\equiv1\pmod6,\qquad Q\equiv1\pmod4,\qquad
 \alpha_{\lfloor p/3\rfloor}<\frac{Q}{P^2}<\alpha_{\lceil p/3\rceil}.
\]
In particular $Q>0$ and $P^2-4Q<0$.
\end{proposition}
\begin{proof}
Theorem~\ref{luc} gives the parity assertion. By Lemma~\ref{norm}, the element $G_1=P^2-(2+r)Q$ has even valuation at every finite prime. Since $P^2\equiv1\pmod4$,
\[
 G_1\equiv
 \begin{cases}
 r-1&\text{if } Q\equiv3\pmod4,\\
 -(1+r)&\text{if } Q\equiv1\pmod4
 \end{cases}
 \pmod{4\OO}.
\]
Both representatives are global units. By Proposition~\ref{global} with $e=0$, $G_1$ has the same signature as the corresponding unit.

If $Q\equiv3\pmod4$, then $r_1-1>0>r_n-1$ gives $G_1>0>G_n$. This is impossible, since all $G_h$ are positive for $Q<0$, while for $Q>0$ they increase strictly with $h$.

Thus $Q\equiv1\pmod4$. The signs of $-(1+r_h)$ give $G_h<0$ for $h<p/3$ and $G_h>0$ for $h>p/3$. Applying this to
$G_h=P^2(1-(Q/P^2)/\alpha_h)$ at the two consecutive indices bordering $p/3$ gives the interval in the statement. The number $\lfloor p/3\rfloor$ of negative factors must be even because their product is a nonzero square. This forces $p\equiv1\pmod6$. The last assertion follows from $\alpha_h>1/4$.
\end{proof}

For $p\equiv1\pmod6$ the pairs $(\pm1,1)$ do give $U_p=1$, as is seen from the period $0,1,1,0,-1,-1$ of $U_j(1,1)$. This argument does not decide whether $Q/P^2=1$ is forced. Lemma~\ref{parity} excludes all pairs of odd parameters in the polynomial problem.

\section{The small primes}\label{small}

The fields for $p=5,7$ both satisfy \eqref{H}. In Corollary~\ref{checkH}, the orders of $[2]$ and the signature ranks are both $2$ for $p=5$ and both $3$ for $p=7$. There are two reasons for treating these primes separately. For $p=5$ the cofactor of a quadratic is itself quadratic and the last step of Lemma~\ref{degrees} does not apply. For $p=7$ the triple $\{1,5,7\}$ is unavailable. We instead derive equations for a quadratic factor directly from its coefficients. They lead to an elliptic curve for $p=5$ and a genus-two curve for $p=7$.

Write a primitive quadratic factor as $g=UX^2+VX+W$, with $U>0$. For any root $\rho$ of $A_{p-1}$ put $z=1/\rho$. Multiplication of the reciprocal polynomial by $1-z$ gives
\[
 (a+(p-1)d)z^p=a+d\sum_{j=1}^{p-1}z^j.
\]
For $|z|>1$ the right side has smaller modulus than the left. For $|z|=1$ equality in the triangle inequality would force $z=1$, contrary to $A_{p-1}(1)>0$. Thus every root has modulus greater than one. Real roots are negative, and nonreal roots of $g$ are conjugate, so
\begin{equation}\label{UW}
 W>U>0 .
\end{equation}

\subsection{The quartic case}
Suppose $A_4=g(bX^2+cX+e)$ and write $H=U+W$. The three second differences of the coefficients give
\[
 \begin{pmatrix}
 H-2V&V-2U&U\\
 V-2W&H-2V&V-2U\\
 W&V-2W&H-2V
 \end{pmatrix}
 \begin{pmatrix}b\\c\\e\end{pmatrix}=0 .
\]
The determinant $J=H^3-2H^2V+3HV^2-4V^3-5UW(H-2V)$ vanishes. If $H=2V$, then $J=2V^3$, contrary to $H>0$. Put
\[
 \xi=\frac{20(H-4V)}{H-2V},\qquad
 \eta=\frac{200(U-W)}{H-2V}.
\]
The identity $\eta^2-\xi^3+100\xi^2-2000\xi=32000J/(H-2V)^3$ gives a rational point with $\eta\ne0$ on
\begin{equation}\label{E5}
 E_5\colon \eta^2=\xi^3-100\xi^2+2000\xi .
\end{equation}

\begin{proposition}\label{quartic}
The group $E_5(\Q)$ consists of the point at infinity and $(0,0)$. In particular, $A_4$ has no quadratic factor over $\Q$ for any positive integers $a,d$.
\end{proposition}
\begin{proof}
Use the standard $2$-isogeny descent \cite[Ch.~3]{ST} on the pair
\[
 E^{(A)}\colon y^2=x^3+Ax^2+2000x,\qquad A=-100,200 .
\]
Here $E^{(-100)}$ denotes $E_5$ in \eqref{E5}. The map $\alpha_A$ to $\Q^\times/\Q^{\times2}$ takes the point at infinity to $1$, $(0,0)$ to $2000$ and a point with $x\ne0$ to $x$. For $r_0=\rank E_5(\Q)$ we have
\[
 2^{r_0+2}=|\operatorname{im}\alpha_{-100}|\,|\operatorname{im}\alpha_{200}|.
\]
A squarefree representative $b$ of an image class belongs to $\{\pm1,\pm2,\pm5,\pm10\}$, since the valuation of $x$ at any prime away from $2000$ is even. Substituting $x=bM^2/N^2$ with $\gcd(M,N)=1$ into the curve equation gives
\begin{equation}\label{quarticeqn}
 Z^2=bM^4+AM^2N^2+(2000/b)N^4
\end{equation}
for an integer $Z$, since $Z=yN^3/(bM)$ has integral square.

Both images contain $1,5$. Up to multiplication by $5$ the remaining cases are $b=2,-2,-1$. For $b=\pm2$ the valuation at $2$ of the right side of \eqref{quarticeqn} is one if $M$ is odd and three if $M$ is even. Also $E^{(-100)}$ has no point with $x<0$.

Take $A=200$ and $b=-1$. For odd $M$ the right side is $7$ modulo $8$. If $M=2m$, then $N$ is odd and
\[
 (Z/4)^2=-m^4+50m^2N^2-125N^4=500N^4-(m^2-25N^2)^2 .
\]
For even $m$ this is $3$ modulo $8$. For odd $m$ we have $8\mid m^2-25N^2$, so the result is $20$ modulo $32$, also impossible for a square. Both images therefore have order two, giving $r_0=0$.

The primes $3,11$ are of good reduction and direct counts give $\#E_5(\F_3)=2$ and $\#E_5(\F_{11})=16$. Reduction at $3$ bounds the prime-to-$3$ torsion by two, and reduction at $11$ excludes $3$-torsion. The two indicated points exhaust $E_5(\Q)$, contrary to the requirement $\eta\ne0$ for a quadratic factor.
\end{proof}

This argument includes the case of \cite[Theorem~4]{Kakuma} and does not require $a\ge d$.

\subsection{The genus-two curve for \texorpdfstring{$p=7$}{p=7}}
Set $H=U+W$, $t=V/H$, $b=UW/H^2$, and
\[
 B(t)=1-2t+3t^2-4t^3,\qquad C(t)=B(t)+5t^4-6t^5 .
\]
Write $R_j^*=\ell_jX+c_j$ for the remainder of $X^j$ modulo $g$. Then $R_0^*=1$, $R_1^*=X$ and
\[
 R_{j+2}^*=-(V R_{j+1}^*+W R_j^*)/U .
\]
Divisibility requires $\sum_{j=0}^6(a+(6-j)d)R_j^*=0$. Applying the recurrence to the determinant of the two equations in $a,d$ gives
\[
 \begin{vmatrix}
 \sum\ell_j & \sum(6-j)\ell_j\\
 \sum c_j & \sum(6-j)c_j
 \end{vmatrix}
 =\frac{H^5}{U^5}\bigl(14(1-2t)b^2-7B(t)b+C(t)\bigr).
\]
Thus
\begin{equation}\label{p7eq}
 14(1-2t)b^2-7B(t)b+C(t)=0 .
\end{equation}
Putting $z=28(1-2t)b-7B(t)$ yields
\begin{align}
 z^2&=49B(t)^2-56(1-2t)C(t)\notag\\
 &=112t^6-280t^5+497t^4-420t^3+98t^2+28t-7 .\label{H7}
\end{align}
The sextic on the right has discriminant $2^{23}7^{17}$. Its smooth projective model $H_7$ has genus two. Since $112$ is not a rational square, there is no rational point at infinity.

\subsection{Determination of the rational points on \texorpdfstring{$H_7$}{H7}}
\begin{proposition}\label{seven}
The rational points of $H_7$ are given by
\begin{equation*}\tag{C7}\label{input7}
 H_7(\Q)=\{P_+,P_-\},\qquad P_\pm=(1/2,\pm7/4).
\end{equation*}
Consequently $A_6$ has no quadratic factor over $\Q$ for any positive integers $a,d$.
\end{proposition}

\begin{proof}
Both points lie on $H_7$. Put $J_7=\operatorname{Jac}(H_7)$ and $D_7=[P_+-P_-]$. The primes $q=3,5$ are of good reduction. Counting the points over $\F_q$ and $\F_{q^2}$, including those at infinity, gives the following table. Here $N_j=\#H_7(\F_{q^j})$.
\[
 \begin{array}{cccc}
 \toprule
 q&N_1&N_2&\#J_7(\F_q)=(N_1^2+N_2)/2-q\\ \midrule
 3&6&16&23\\
 5&4&34&20\\
 \bottomrule
 \end{array}
\]
There are $\binom{N_1+1}{2}+(N_2-N_1)/2$ rational effective divisors of degree two. Each rational class of degree two contains one such divisor by Riemann--Roch, except the canonical class, which contains $q+1$. Subtracting the class of $2P_+$ identifies $\operatorname{Pic}^2$ with $J_7$, giving the formula in the last column.

Reduction at $3$ shows that the prime-to-$3$ torsion has order dividing $23$, and reduction at $5$ excludes both $3$- and $23$-torsion. Thus $J_7(\Q)$ is torsion-free. The class $D_7$ is nonzero, since a function with divisor $P_+-P_-$ would give a degree-one map to $\mathbf P^1$. Consequently $D_7$ has infinite order.

We ran the following code in a fresh \href{https://magma-maths.org/calc/}{Magma Online Calculator} session (V2.30-1) \cite{BCP,Magma}. We used the default rigorous bounds for class group computations.

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{verbatim}
GetVersion();
R<t> := PolynomialRing(Rationals());
f := 112*t^6-280*t^5+497*t^4-420*t^3+98*t^2+28*t-7;
C := HyperellipticCurve(f);
J := Jacobian(C);
A := C![1,14,2]; B := C![1,-14,2];
D := J![A,B];
print "Genus", Genus(C);
print "Discriminant", Factorization(Integers()!Discriminant(f));
print "Order(D)", Order(D);
assert Order(D) eq 0;
r := RankBound(J);
print "RankBound(J)", r;
assert r eq 1;
S := Chabauty(D : ptC := A);
print "Number of points", #S;
print S;
assert {P : P in S} eq {A,B};
print "All assertions passed";
\end{verbatim}
\end{minipage}\par

\medskip\noindent\begin{minipage}{\linewidth}
The computation gave the following output.
\small
\begin{verbatim}
2 30 1
Genus 2
Discriminant [ <2, 23>, <7, 17> ]
Order(D) 0
RankBound(J) 1
Number of points 2
{ (1 : -14 : 2), (1 : 14 : 2) }
All assertions passed
\end{verbatim}
\end{minipage}\par\smallskip

The weighted projective coordinates $(X:Y:Z)$ with $Z\ne0$ represent $(X/Z,Y/Z^3)$. Thus \texttt{A}, \texttt{B} and \texttt{D} are $P_+$, $P_-$ and $D_7$, respectively. The two points in the output have affine coordinates $(1/2,\pm7/4)$.

The zero returned by \texttt{Order(D)} denotes infinite order, in agreement with the reduction argument. Together with the upper bound returned by \texttt{RankBound(J)}, this proves
\[
 \rank J_7(\Q)=1 .
\]

To see why the point list is complete, consider the call to \texttt{Chabauty}. The version with one positional argument combines Chabauty's method with the Mordell--Weil sieve. It returns all rational points whose images under $P\mapsto[P-P_+]$ lie in the saturation of $\langle D_7\rangle$ in $J_7(\Q)$ \cite{Magma}. Since $D_7$ has infinite order and the rank is one, $\langle D_7\rangle$ has finite index in $J_7(\Q)$. Thus a nonzero multiple of every element of $J_7(\Q)$ lies in $\langle D_7\rangle$, and the saturation is all of $J_7(\Q)$. Thus the output proves \eqref{input7} without requiring $D_7$ to generate $J_7(\Q)$.

We now return to the quadratic factor. By \eqref{input7} we have $t=1/2$. At this value the coefficient of $b^2$ in \eqref{p7eq} vanishes, so we use that equation directly. Since $B(1/2)=1/4$ and $C(1/2)=3/8$, it gives
\[
 -\frac74 b+\frac38=0,\qquad b=\frac3{14}.
\]
It follows that
\[
 \left(\frac{U-W}{U+W}\right)^2=1-4b=\frac17 ,
\]
which is impossible over $\Q$.
\end{proof}

\begin{corollary}\label{allsmall}
Let $p\ge5$ be a prime satisfying \eqref{H}. For all positive integers $a,d$, the polynomial $A_{p-1}$ has no quadratic factor over $\Q$. If it is reducible, it is the product of a simple linear factor and an irreducible factor of degree $p-2$.
\end{corollary}
\begin{proof}
Theorem~\ref{main} treats $p\ge11$. Propositions~\ref{quartic} and~\ref{seven} exclude quadratic factors for $p=5,7$. In both cases this also excludes two linear factors, counted with multiplicity. For $p=5$ two factors of degree at least three are impossible by degree, and for $p=7$ they are excluded by Lemma~\ref{degrees}.
\end{proof}

The lower bound on $p$ is necessary. For $p=3$ the field $K=\Q$ satisfies \eqref{H}, but the polynomial itself is quadratic, and $(a,d)=(1,7)$ gives $A_2(X)=(X+3)(X+5)$.
\clearpage
\section{Cyclotomic square classes and spectral heights}\label{height}

We remove the field condition \eqref{H} by combining descent on elliptic curves with a spectral height estimate. The link is the prime product $\mathcal P_4$ defined in \eqref{Crads}. It measures ramification in the field of definition of a half, and the height estimate gives a lower bound for its logarithm.

\begin{theorem}\label{spmain}
For every prime $p\ge11$ and all coprime nonzero integers $P,Q$ with $2\mid PQ$, the integer $U_p(P,Q)$ is not a square.

Consequently, for every prime $p\ge5$ and all positive integers $a,d$, the polynomial $A_{p-1}$ has no quadratic factor over $\Q$. If it is reducible, it is the product of a simple linear factor and an irreducible factor of degree $p-2$.
\end{theorem}

For $p\ge163$ we bound $\mathcal P_4$ using the local inequality \eqref{SH}, which we deduce from the spectral height theorem in Section~\ref{Cinput}. The divisibility $p\mid P$ gives the polynomial assertion directly from the height bounds. A separate finite search completes the Lucas argument without the restriction $p\mid P$. For $11\le p\le157$ we adapt the descent of Sections~\ref{cyc}--\ref{terminal} to all primes above $2$ simultaneously. The finite tests in this range depend only on $p$ and three cases for the parameters.

\subsection{Odd valuations and fields of definition}\label{Cram}
Let $p\ge11$ be prime and $P,Q$ coprime nonzero integers. For now we allow either parity of $PQ$. Write
\[
 \Delta=P^2-4Q,\qquad \lambda+\mu=P,\qquad\lambda\mu=Q .
\]
Call the pair nondegenerate if $\Delta\ne0$ and $\lambda/\mu$ is not a root of unity. A repeated root gives $(P,Q)=(\pm2,1)$ and $U_p=p$. For distinct roots whose ratio is a root of unity, $P^2/Q-2$ is an integer in $[-2,2]$. Coprimality and $P\ne0$ then give $(P,Q)=(\pm1,1)$, excluded by $2\mid PQ$. Hence we may restrict attention to nondegenerate pairs. The assertions about fields of definition below do not require $U_p$ to be a square.

Define
\begin{equation}\label{Crads}
 \mathcal P_1=\prod_{\substack{q\nmid6Q\Delta\\v_q(U_p)=1}}q,\qquad
 \mathcal P_4=\prod_{\substack{q\nmid6Q\Delta\\v_q(U_p)\ {\rm odd}}}q,\qquad
 c_p=\begin{cases}p&p\mid\Delta,\\1&p\nmid\Delta.\end{cases}
\end{equation}
Here and below $q$ runs over rational primes. Clearly $\mathcal P_1\mid \mathcal P_4$. In fact
\begin{equation}\label{Csq}
 \mathcal P_4=1\quad\Longleftrightarrow\quad |U_p|/c_p\text{ is a square in }\Z .
\end{equation}
To see this, a prime dividing $Q$ cannot divide $U_p$ by \eqref{rec}. At a prime $q\nmid Q$ with distinct roots modulo $q$, divisibility of $U_p$ implies that their ratio has order $p$ in $\F_{q^2}^\times$. At a repeated root $U_p\equiv p\lambda^{p-1}\pmod q$. In particular $\gcd(U_p,6Q)=1$, and the only possible common prime of $U_p$ and $\Delta$ is $p$. When $p\mid\Delta$, the expansion
\[
 2^{p-1}U_p=\sum_{k=0}^n\binom p{2k+1}P^{p-2k-1}\Delta^k
\]
has just one term of valuation one, namely the first. All others have valuation at least two, including the last since $n\ge5$. This proves \eqref{Csq}.

For $\eps=0$ or $1$ use the notation of Section~\ref{cyc},
\[
 x=-(-1)^\eps Q/P^2,\qquad e_i=-(-1)^\eps\alpha_i,\qquad
 b_i=x-e_i=(-1)^\eps\gamma_i/P^2 .
\]
For a set $I$ of three indices let $T$ be either point above $x$ on \eqref{E} over $\overline{\Q}$. Let $D_{\rm odd}(J/K)$ denote the odd part of the absolute norm of the relative discriminant ideal of $J/K$.

\newpage
\begin{proposition}\label{Cdisc}
For $q\nmid6Q\Delta$, the prime $q$ divides $\mathcal P_4$ if and only if it ramifies in the $4$-division field over $\Q$ of
\[
 E_p\colon Y^2=X(X-\lambda^p)(X-\mu^p).
\]
For any $T'$ with $2T'=T$, put $M=K(T)$ and $F=K(T')$. Then
\begin{equation}\label{Codd}
 D_{\rm odd}(M/K)=c_p\mathcal P_4^3,\qquad
 D_{\rm odd}(F/K)=(c_p\mathcal P_4^3)^{[F:M]} .
\end{equation}
If $\mathcal P_4>1$, the $n$ classes of the $b_i$ in $K^\times/\sq$ are independent. In that case $[M:K]=2$ and $[F:M]=4$ for every $I$.
\end{proposition}

\begin{proof}
Over the maximal unramified extension of $\Q_q$ the two roots $\lambda,\mu$ and their difference are units, and every unit is a square. A point on a split cubic is divisible by two precisely when the three differences of its abscissa from the roots are squares, allowing zero \cite[Theorem~2.1]{BZ}. Applying this to the nonzero $2$-torsion of $E_p$ leaves just $\lambda^p-\mu^p=(\lambda-\mu)U_p$ to test. All halves of a given point differ by rational $2$-torsion over this local extension. This proves the ramification criterion.

The same test on \eqref{E} gives
\[
 M=K\Bigl(\sqrt{\textstyle\prod_{i\in I} b_i}\Bigr),\qquad
 F=K\bigl(\sqrt{b_i}:i\in I\bigr).
\]
Indeed $K(T')$ contains $T$ and hence all three square roots, and the field generated by the roots contains every half by \eqref{halving}.

If $q\mid \mathcal P_4$, Frobenius fixes or interchanges $\lambda,\mu$ modulo $q$. The order calculation above gives $q\equiv\pm1\pmod p$, so $q$ splits completely in $K$. Each $\gamma_i$ has norm $U_p$ by \eqref{factor}, since $\alpha_i$ is a totally positive unit. No two $\gamma_i$ have a common prime above $q$ by Lemma~\ref{prime}. Hence each $\gamma_i$ has positive valuation at exactly one of the $n$ primes above $q$, and there the valuation is $v_q(U_p)$. The parity vectors of the $b_i$ at these primes form a permutation matrix, since $P^2$ contributes only even valuations. This proves independence and gives the degrees by elementary Kummer theory.

At $\pp$ every $\gamma_i$ has valuation $v_p(U_p)$ by conjugacy. At all other odd primes outside $\mathcal P_4$ the valuations are even, by the same argument as in Lemma~\ref{norm}, which uses no part of \eqref{H}. The product of three $b_i$ therefore has odd valuation at exactly three primes above each $q\mid \mathcal P_4$, and also at $\pp$ if $p\mid\Delta$. At an odd prime, adjoining square roots of units is unramified. Thus every odd prime ramified in $F/K$ has ramification index two and already ramifies in $M/K$. Each contributes exponent one to the relative discriminant of $M/K$, and $F/M$ is unramified at odd primes. The tower formula gives \eqref{Codd} \cite[Theorem~12.27 and Proposition~12.28]{Suth}.
\end{proof}

For instance, $U_{11}(2,11)=43^2\cdot89$ gives $\mathcal P_4=89$. For each of the ten triples, the two odd discriminant norms are $89^3$ and $89^{12}$.

\subsection{The local spectral height inequality}\label{Cinput}
We derive the form of the spectral height inequality needed in Section~\ref{Cbound} from OpenAI \cite[Theorem~3.3]{OAIheight}. We use the profiles of \cite[\S\S 4.1--4.2]{OAIBeal} and the local estimates of Ercan \cite[\S 2]{Ercan}. Keeping the weights at individual places allows us to separate the losses at primes dividing $Q$ from those at primes dividing $\Delta$.

Write $\rho=\exp(2\pi i/3)$ and put
\[
 P_u=[1-u:\rho-\rho^2u],\qquad
 \mathcal G=\frac2{\sqrt3}\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\]
Let $h$ be the absolute logarithmic Weil height for the maximum norm. In $h_{\mathcal G}$ we use the Hermitian norm with Gram matrix $\mathcal G$ at infinity. The targets $P_\omega$ for $\omega^6=1$ are rational. Their primitive rows up to sign are $(0,1),(1,0),(1,-1)$ for $\omega^3=1$ and $(2,-1),(1,1),(1,-2)$ for $\omega^3=-1$. Hence
\[
 h_{\mathcal G}(P_\omega)=S_j=\tfrac12\log(2/\sqrt3)+\tfrac j2\log3
 \qquad\bigl(\omega^3=(-1)^j,\ j=0,1\bigr).
\]

Fix a finite Galois extension $L/\Q$ containing $u$ and $\rho$. For each finite place $v\mid q$ normalize $v(q)=1$ and put $n_v=[L_v:\Q_q]/[L:\Q]$. Choose a weight $w\ge0$ and a basis $a,b$ of $\Z^2$ such that $P_u=[a+s b]$ with $v(s)\ge0$. Write $S(v)=h_{\mathcal G}([a])$. If $w>0$, require $[a]=P_\omega$ for some $\omega^6=1$, so $S(v)=S_j$. At weight zero the basis must still lie in $\mathrm{GL}_2(\Z)$. We may then use the coordinate rows, interchanging them if necessary to make $s$ integral. For a fixed point and place we use the same basis and weight at every frequency.

We use the first coefficient $\partial s$ of \cite[\S\S 2.1 and 2.3]{OAIheight}. In Fontaine's ring $A_{\rm inf}$ choose Teichm\"uller lifts $\langle s\rangle,\langle q\rangle$ from compatible systems of $q$-power roots and put $\xi=q-\langle q\rangle$. With $\theta$ the evaluation map and $\widetilde s$ the algebraic lift modulo $\xi^2$ in $A_{\rm inf}[1/q]$, put
\[
 \partial s=\theta\bigl((\widetilde s-\langle s\rangle)/\xi\bigr).
\]
Changing the compatible roots for $s$ changes $\partial s$ by an element of $s\OO_{\mathbb C_q}$. Choose real numbers $0\le c\le v(s)$ and $d_0\le\min(c,v(\partial s))$ at each place. We allow $d_0<0$ and require $w,c,d_0$ to vanish outside a finite set. Set
\[
 I_0(t)=0,\qquad I_1(t)=\min\{t/2,c-t/2\},\qquad
 I_2(t)=\min\{t,d_0,2c-t\}.
\]
We use the two profiles
\[
 D=2\cdot\one_{[1,2)}+\one_{[2,5)},\qquad X=2\cdot\one_{[1,4)}.
\]
For $A\in\{D,X\}$ put
\[
 R_A=\int_0^\infty A(z)\frac{dz}{z^2},\qquad
 J_v=\int_0^\infty I_{A(z)}(zw)\frac{dz}{z^2},\qquad
 g_v=\frac{J_v-w S(v)}{R_A}.
\]
In particular $R_D=13/10$ and $R_X=3/2$.

\begin{heightcor}[Local spectral height inequality]
For $P_u\notin\mathbb P^1(\Q)$ and either profile,
\begin{equation*}\tag{$\mathrm{SH}_{\rm loc}$}\label{SH}
 \sum_q\sum_{v\mid q} n_v g_v\log q\le h_{\mathcal G}(P_u).
\end{equation*}
\end{heightcor}

\begin{proof}
Take the constant mark $P(z)=P_u$ on the support of $A$ in \cite[\S 2.1]{OAIheight}. Since $\mathcal G$ is positive definite of determinant one, its positive square root is an admissible matrix in $\mathrm{SL}_2(\mathbb R)$ and gives precisely $h_{\mathcal G}$. In the normalization of that paper we use
\[
 \nu_v=(\log q)v,\qquad
 (\widehat w_v,\widehat c_v,\widehat d_v)=(\log q)(w,c,d_0).
\]
The two minima are homogeneous in $(w,c,d_0)$. Thus \cite[Lemma~2.4]{OAIheight} gives a contribution of at least $I_{A(z)}(zw)\log q$ against $dz/z^2$ for each isolated frequency $z$. Separating all slots in the lower bound of \cite[(2.7)]{OAIheight} gives $D_v^0\ge J_v\log q$. The definition in \cite[(2.2)]{OAIheight} therefore yields
\[
 G_v=D_v^0-\tfrac12 C_q^0(A)\ge J_v\log q-\tfrac12 C_q^0(A),
 \qquad
 C_q^0(A)=(\log q)\sum_{k\ge1}\int_0^\infty A(z)A(z/q^k)\frac{dz}{z^2}.
\]

The mark is nonrational, so \cite[Theorem~3.3, (3.8)]{OAIheight} allows the chosen weights without a stability condition. For $w>0$ the coefficient of $\widehat w_v$ is
$\max\{S(v),-\tfrac12\int_0^\infty A(z)\,dz/z\}=S(v)$ since $S_j>0$. For $w=0$ the charge vanishes. Thus the theorem gives
\[
 \sum_q\sum_{v\mid q} n_v\bigl(G_v-\widehat w_v S(v)\bigr)
 \le R_A h_{\mathcal G}(P_u)+\tfrac12\bigl(C_P(A)+D_P(A)\bigr),
\]
where $C_P,D_P$ are the forms of \cite[(2.3)--(2.4)]{OAIheight}. Taking every reflection sign to be $+1$ gives an upper bound $D_+(A)$ for $D_P(A)$. Substituting the lower bound for $G_v$ and using $\sum_{v\mid q}n_v=1$, we obtain
\[
 \sum_q\sum_{v\mid q}n_vg_v\log q\le h_{\mathcal G}(P_u)+\Phi_A,\qquad
 \Phi_A=\frac{C_P(A)+D_+(A)+\sum_q C_q^0(A)}{2R_A}.
\]
In particular the scalar contact occurs once in the numerator, with a positive sign.

We give the sign calculation for completeness, following \cite[(4.3)--(4.4) and \S 4.2]{OAIBeal}. Only $q^k=2,3,4$ can contribute to the contacts, and integrating over the overlaps gives
\[
 \sum_q C_q^0(D)=\tfrac{13}{20}\log2+\tfrac4{15}\log3,\qquad
 \sum_q C_q^0(X)=\log2+\tfrac13\log3.
\]
In the variable $t=1/z$, the intervals and their orders are $([1/5,1/2],1)$ and $([1/2,1],2)$ for $D$, and $([1/4,1],2)$ for $X$. Put $F(t)=t\log t$, $F(0)=0$, and $\Gamma_0=\gamma_{\rm E}+\log(2\pi)$, where $\gamma_{\rm E}$ is Euler's constant. Each interval $([l,h],b)$ contributes
\[
 \tfrac12 b^2\bigl(F(h)-F(l)-F(h-l)-(h-l)\Gamma_0\bigr)
\]
to $C_P$. For $D$ the two intervals have the same mark. Writing $([l',h'],b')$ for the second interval, with $h\le l'$, we therefore add the single cross term
\[
 -\tfrac12bb'\bigl(F(h'-l)-F(l'-l)-F(h'-h)+F(l'-h)\bigr).
\]
For $D_+$ each ordered pair of intervals, including a repeated interval, contributes
\[
 \tfrac14bb'\bigl(F(h+h')-F(h+l')-F(l+h')+F(l+l')\bigr).
\]
These formulas follow by integrating $1/|t-t'|$ and $1/(t+t')$ using $F''(t)=1/t$. Substitution gives
\[
 \begin{aligned}
 156\Phi_D&=132\log2-137\log3+90\log5+21\log7-69\Gamma_0,\\
 18\Phi_X&=69\log2-7\log3-15\log5-9\Gamma_0.
 \end{aligned}
\]
The elementary bound $\sum_{j=1}^m 1/j\ge1+\log((m+1)/2)$ gives $\Gamma_0\ge1+\log\pi>2$. With $\log2<0.70$, $\log3>1.09$, $1.60<\log5<1.61$ and $\log7<1.95$, both expressions are negative. These logarithmic bounds also follow from the series in Section~\ref{Clarge}. Dropping $\Phi_A$ proves \eqref{SH}.
\end{proof}

\smallskip\noindent
\emph{Local estimates.} In a local field containing $s$ with absolute ramification index $e$, we have \cite[\S 2.2, (4)]{Ercan}
\begin{equation}\label{Cder}
 v(\partial s)\ge v(s)-1-v_q(e).
\end{equation}
If $s$ is integral and unramified, then $\partial s$ is integral. As in \cite[Lemma~4.1]{OAIBeal}, if $F(t_1,\ldots,t_k)=0$ is a polynomial relation over $\Z_q$ on integral elements, then $\sum_i F_{t_i}(t)\partial t_i$ is integral. Indeed, expand at the multiplicative lifts modulo $\xi^2$ and use $\ker\theta=(\xi)$ in $A_{\rm inf}$. This also proves the unramified assertion by a separable equation modulo $q$. For \eqref{Cder}, apply the rule to the Eisenstein polynomial $f$ of a uniformizer $\pi$ over the maximal unramified subfield, treating the coefficients as additional variables with integral first coefficients. The terms of $f'(\pi)$ have distinct valuations modulo one, so $v(f'(\pi))\le v_q(e)+(e-1)/e$. This bounds the loss for $\partial\pi$ and for the coefficient of any integral unit written as a polynomial in $\pi$. Factoring $s$ as a unit times a power of $\pi$ and using compatible multiplicative lifts gives \eqref{Cder}. Thus $e$ may be computed before passage to the common Galois extension.

We will also use the polynomial rule to change coordinates. Suppose $t$ is integral and $s=(a_0+a_1t)/(b_0+b_1t)$, with unramified integral coefficients and unit denominator. Applying the rule to $(b_0+b_1t)s-a_0-a_1t=0$ gives
\[
 v(\partial s)\ge\min\{0,v(\partial t)\}.
\]
Thus we may use a convenient local parameter $t$ while retaining the prescribed basis of $\Z^2$ for $s$.

The following rows of \cite[\S 2.1]{Ercan} suffice. Each $w_j$ is used at the target of height $S_j$. The last two columns give strict lower bounds on $g_v$.
\begin{equation}\label{Ctable}
 \begin{array}{cccccc}
 \toprule
 A&(c,d_0)&w_0&w_1&j=0&j=1\\
 \midrule
 D&(2,1)&0.77&0.58&0.487962&0.204498\\
 X&(1,1)&0.48&0.37&0.30977&0.15530\\
 \bottomrule
 \end{array}
\end{equation}
All terminating decimals here are exact rationals. To check the table, split the integral at the intersections of the affine functions defining the minima and integrate $(az+b)/z^2$ as $a\log z-b/z$. Scaling $(c,d_0,w)$ by a positive factor scales $g_v$ by the same factor. Decreasing $d_0$ by $\delta\ge0$ costs at most $5\delta/13$ for $D$ and $\delta/2$ for $X$, by integrating over the intervals of order two. We also use this at $w=c=0$.

\subsection{A lower bound for the product of ramified primes}\label{Cbound}
For a nondegenerate pair write
\[
 B=\max(|\lambda|,|\mu|),\qquad H_B=\log B,\qquad
 \gamma=\lambda/\mu,\qquad y=\gamma^p .
\]
The algebraic integers $\lambda,\mu$ have no common prime divisor since $P,Q$ are coprime. The maximum of their absolute values at infinity is the same at every embedding. Thus $h(y)=pH_B$.

\begin{proposition}\label{Cineq}
Let $p\ge163$ and let $(P,Q)$ be nondegenerate. For either parity of $PQ$ we have
\begin{align}
 \left(\frac{19p}{3000}-0.173-\frac5{13}\right)H_B
 &\le 0.173\log \mathcal P_1+C &&(\Delta>0),\label{Creal}\\
 \left(\frac{49p}{1500}-\frac54\right)H_B
 &\le \tfrac14\log \mathcal P_1+7.20 &&(\Delta<0),\label{Cimag}
\end{align}
where $C=1.90$ if $2\mid PQ$ and $C=2.15$ otherwise. Both bounds hold with $\mathcal P_4$ in place of $\mathcal P_1$. Equivalently, the latter bounds use
\[
 \log \mathcal P_4=\tfrac13\bigl(\log D_{\rm odd}(M/K)-\log c_p\bigr)
\]
for every choice of the three roots.
\end{proposition}

\begin{proof}
We follow the two changes of variable of \cite[\S 2.3]{Ercan}. We keep the losses at primes dividing $Q$ separate from those at primes dividing $\Delta$. The coefficient rows of $(1-u,\rho-\rho^2u)$ are orthogonal for $\mathcal G$, each of norm $3^{1/4}$. They are integral at every finite place. Hence
\begin{equation}\label{Chmark}
 h_{\mathcal G}(P_u)\le h(u)+\tfrac14\log3+\tfrac12\log2 .
\end{equation}
If $P_u$ is rational, inversion of this linear fractional transformation gives $u\in\Q(\rho)$ with $\bar u=u^{-1}$. Away from $3$ its determinant is a unit. In particular when $u$ is close to $\omega$ the local coordinate $s$ has valuation $v(u-\omega)$. At $3$ a lower bound is $v(u-\omega)-1/2$ whenever this is positive. Indeed the determinant of the two rows at $u,\omega$ has valuation $v(u-\omega)+v(\rho-\rho^2)$, and making the rows primitive removes at most $v(\rho-\rho^2)$ from each.

\smallskip\noindent
\emph{Real roots.} Take the six solutions of $u^6=y$. Since $P\ne0$ and $\Delta>0$, $|y|\ne1$, so the six points $P_u$ are nonrational. Apply \eqref{SH} with $D$ separately to each point and then average over the six solutions. Write $\bar g_v$ for the mean of their local contributions. The field needed for a single coordinate is obtained by adjoining the two roots, $\rho$ and a sixth root. Its ramification index divides $24$.

Suppose $q\ge5$ and $q\nmid Q\Delta$. Then $v(1-y)=v_q(U_p)=m$ by
\begin{equation}\label{Cdiff}
 1-y=-(\lambda-\mu)U_p/\mu^p .
\end{equation}
The extensions at $q$ are unramified. For $m\ge2$ the six roots are close to the six distinct targets, each to order $m$, and \eqref{Cder} gives $v(\partial s)\ge m-1\ge m/2$. Scale the first row of \eqref{Ctable} by $m/2$. Three targets have each height, giving
\[
 \bar g_v\ge\tfrac m4(0.487962+0.204498)>0.173m .
\]
For $m=0,1$ weight zero gives zero loss by integrality. It is the omission of the case $m=1$ that produces $\log \mathcal P_1$ in \eqref{Creal}.

If $q\ge5$ divides $Q$, one of $u,1/u$ has valuation $p\,v_q(Q)/6$. Its first coefficient is integral by \eqref{Cder}. After dividing the row by $u$ if $v(u)<0$, use the coordinate with unit denominator. The change of coordinates above gives zero loss at weight zero.

If $q\ge5$ divides $\Delta$, put $a_q=v_q(\Delta)$ and $m=v_q(U_p)$. By \eqref{Cdiff} the contact with a sixth root has order $a_q/2+m$. When $q\ne p$, $m=0$ and \eqref{Cder} gives a lower bound of $-1/2$ for $v(\partial s)$. This costs at most $5/26$ at weight zero. When $q=p$, $m=1$ and there is no loss. Since $0.173<5/26$, in both cases
\[
 \bar g_v\ge 0.173m-\tfrac5{26}a_q .
\]

At $3$ an integral chart has $v(\partial s)\ge-2$, at a cost of at most $10/13$. At $2$ with $2\mid Q$, the valuation $p\,v_2(Q)/6$ exceeds $1+v_2(24)$, so the preceding argument at primes dividing $Q$ still applies. If $P,Q$ are both odd, $\gamma$ is an unramified unit at $2$. The relation $u^6=\gamma^p$ gives $v(\partial u)\ge-1$ and the loss is at most $5/13$.

For even $P$, put $D_*=\Delta/4$. The unit $\mu=P/2\pm\sqrt{D_*}$ has $v(\partial\mu)\ge-1-v_2(D_*)/2$ by the polynomial rule. In $\mu(\gamma+1)=P$ the coefficient of $\partial\mu$ is divisible by $2$, so $v(\partial\gamma)\ge-v_2(D_*)/2$. Consequently
\[
 v(\partial u)\ge-1-v_2(D_*)/2=-v_2(\Delta)/2 .
\]
Here $\rho$ is unramified and the determinant is a unit. The same lower bound holds for the coefficient in an integral chart with unit denominator. We can therefore include the cost at $2$ in the term $\tfrac5{26}\log|\Delta|$.

With $\delta=1$ for odd $PQ$ and $\delta=0$ otherwise, summation and \eqref{Chmark} now give
\[
\begin{split}
 0.173\bigl(\log|U_p|-\log \mathcal P_1\bigr)
 &\le \frac{pH_B}{6}+\frac5{26}\log|\Delta|+\frac{\log3}4+\frac{\log2}2\\
 &\hspace{15mm}+\frac{10}{13}\log3+\delta\frac5{13}\log2 .
\end{split}
\]
For roots of the same sign, the divided difference gives $|U_p|\ge B^{p-1}$. For opposite signs, $|\lambda^p-\mu^p|\ge B^p$ and $|\lambda-\mu|\le2B$. Thus $|U_p|\ge B^{p-1}/2$ in either case. Using $|\Delta|\le4B^2$ proves \eqref{Creal}. The resulting constants are less than $1.852823$ and $2.119418$, respectively for even and odd $PQ$.

\smallskip\noindent
\emph{Nonreal roots.} Now $B=\sqrt Q$. All conjugates of $y$ have modulus one, and $y$ is nonrational by nondegeneracy. The product formula gives
\[
 \sum_q\sum_{v\mid q}n_v\max(0,v(y))\log q=h(y)=pH_B .
\]
Apply \eqref{SH} with $X$ separately at each point and average over the twelve solutions of
\[
 y=-\frac{(u^6-1)^2}{4u^6},\qquad 1-y=\frac{(u^6+1)^2}{4u^6}.
\]
Rationality of $P_u$ would give $u\in\Q(\rho)$ and $\bar u=u^{-1}$, forcing $y\in\Q$. For $t=u^6$ we have $t+t^{-1}=2-4y$. At a finite place with $|t|_v\ne1$ the larger of $|t|_v,|t|_v^{-1}$ equals $|t+t^{-1}|_v$. At infinity it is at most $1+|t+t^{-1}|_v$. Hence $2h(t)\le h(2-4y)+\log2\le h(y)+\log12$. By \eqref{Chmark}, $h_{\mathcal G}(P_u)<pH_B/12+1$. The additional quadratic for $t$ gives $e\mid48$ in \eqref{Cder}.

For $q\ge5$ dividing $Q$, the prime splits in $\Q(\lambda,\mu)$ since $\Delta\equiv P^2\not\equiv0\pmod q$. On the side with $m=v(y)>0$ we have $v(u^6-1)=m/2$. Each target occurs twice. Scaling the second row of \eqref{Ctable} by $c=m/2$ and taking $d_0=c-1$ gives
\[
 \bar g_v\ge0.232535c-\tfrac12\ge0.116m-\tfrac12 .
\]
On the other side one of $u,1/u$ has valuation $-v(y)/6\ge p/6$, with zero loss. The places with positive valuation have total weight $1/2$ over each such $q$, so the total cost is at most $\tfrac14\log Q$.

For $q\ge5$ not dividing $Q$, let $b=v(1-y)$. When $b=0$, the base field is unramified at $q$ by \eqref{Cdiff}, and the quadratic for $t$ and the sixth roots are unramified by simple-root lifting. When $b>0$, we have $v(u-\eta)=b/2$ for some $\eta^6=-1$. These $\eta$ are unramified units. Apply \eqref{Cder} to $u-\eta$ and use the coordinate rows with unit denominator at weight zero. This gives $v(\partial s)\ge\min(0,b/2-1)$. If $q\nmid\Delta$, $b=v_q(U_p)$, so the only loss is at $b=1$, at most $1/4$. If $q\mid\Delta$, then $b\ge1/2$ and the cost is at most $3/8$.

Finally put $\Lambda_2=5$ and $\Lambda_3=2$. At $q=2,3$ and $m=v(y)>0$, the identity $v(u^6-1)=m/2+v(2)$ holds. For a closest sixth root of unity $\omega$, the other five factors have total valuation at most $v(6)$, by comparison with $\omega-\omega'$ for $\omega'\ne\omega$. Taking account of the determinant, we can use
\[
 c=\max\{0,m/2-\tfrac32\mathbf1_{\{q=3\}}\},\qquad d_0=c-\Lambda_q .
\]
Choose the closest roots compatibly under multiplication by sixth roots of unity in each of the two orbits of solutions. Again each target occurs twice, so
$\bar g_v\ge0.232535c-\Lambda_q/2\ge0.116m-\Lambda_q$.
If $c=0$ or $m\le0$ we use weight zero, with loss at most $\Lambda_q/2$. This yields
\[
 0.116pH_B\le\frac{pH_B}{12}+1+\tfrac14\log \mathcal P_1+
 \tfrac14\log Q+\tfrac38\log|\Delta|+5\log2+2\log3 .
\]
Since $Q=B^2$, $|\Delta|\le4B^2$ and $1+\tfrac38\log4+5\log2+2\log3<7.20$, this proves \eqref{Cimag}. The final assertion follows from $\mathcal P_1\mid \mathcal P_4$ and \eqref{Codd}.
\end{proof}

\subsection{Large prime indices}\label{Clarge}
Write $a_p$ and $b_p$ for the coefficients of $H_B$ in \eqref{Creal} and \eqref{Cimag}, respectively. Both are positive and increasing for $p\ge163$.

\begin{proof}[Direct proof of the polynomial assertion for $p\ge163$]
By Lemmas~\ref{degrees}--\ref{parity}, a quadratic factor would give coprime nonzero integers $P,Q$ with $p\mid P$, $U_p=d^2$ and $2\mid PQ$. The divisibility $p\mid P$ excludes the degenerate cases in Section~\ref{Cram}. Thus $\mathcal P_4=1$. Since
\[
 a_{163}\log56>1.90,\qquad b_{163}\log6>7.20,
\]
Proposition~\ref{Cineq} gives $B<56$ for real roots and $B<6$ otherwise. Both contradict $B\ge |P|/2\ge p/2$. Lemma~\ref{degrees} excludes a factorization with both degrees at least three. Exclusion of a quadratic factor also excludes two linear factors counted with multiplicity.
\end{proof}

\begin{proposition}\label{Cpositive}
For every prime $p\ge163$ and every nondegenerate coprime pair of nonzero integers $P,Q$, we have $\mathcal P_4>1$.
\end{proposition}
\begin{proof}
Suppose $\mathcal P_4=1$. Since $U_p(-P,Q)=U_p(P,Q)$, take $P>0$. For real roots the difference between their absolute values is either $\sqrt\Delta$ or $P$, hence at least one. Since $|\lambda\mu|\ge1$, we have $B\ge(1+\sqrt5)/2>8/5$. For nonreal roots $B\ge\sqrt2$, since $Q=1$ would force $P=1$. Now
\[
 a_{163}\log100>2.15,\quad a_{850}\log(8/5)>2.15,\quad
 \tfrac12 b_{700}\log2>7.20 .
\]
Together with $b_{163}\log6>7.20$ these give the bounds in the table. The last column counts the triples for which $|U_p|/c_p$ is a square.
\[
 \begin{array}{lrrrr}
 \toprule
 &\text{Bounds}&\#(p,P,Q)&\#\{p\mid\Delta\}&\text{Squares}\\
 \midrule
 \Delta>0&163\le p<850,\ B<100&644\,025&3\,753&0\\
 \Delta<0&163\le p<700,\ B<6&1\,166&0&0\\
 \bottomrule
 \end{array}
\]
We give the ranges used to reproduce the counts. For each prime in the first row take the first integer $2\le L\le100$ for which $a_p\log L>2.15$ is certified by the lower bound below. The conditions $\Delta>0$ and $B<L$ are equivalent to
\[
 1\le P<2L,\qquad L(P-L)<Q<P^2/4 .
\]
For each prime in the second row take $2\le Q<36$ and $1\le P<2\sqrt Q$, discarding $Q$ if $b_p(\log Q)/2>7.20$ is certified. Retain only nonzero coprime pairs. Compute $U_p$ by \eqref{rec} or its doubling formulas and compare $|U_p|/c_p$ with the square of its integer square root. The zero counts contradict \eqref{Csq}.

For all logarithmic comparisons, reduce the argument to $1\le x\le2$ by inversion and powers of two. With $z=(x-1)/(x+1)$, the lower bound $2\sum_{j=0}^{24}z^{2j+1}/(2j+1)$ for $\log x$ has error at most $2z^{51}/(51(1-z^2))$. The same rational bounds verify \eqref{Ctable} and the rounded constants in Proposition~\ref{Cineq}.
\end{proof}

By Propositions~\ref{Cdisc} and~\ref{Cpositive}, any three of the $n$ factors give $[F:K]=8$ in this range. Since $q\mid \mathcal P_4$ implies $q\ge2p-1$, \eqref{Codd} gives $D_{\rm odd}(F/K)\ge c_p^4(2p-1)^{12}$. This conclusion requires only an odd valuation. It leaves open whether $\mathcal P_1>1$ throughout this range.

\subsection{Descent at several dyadic primes}\label{Cfinite}
For the remaining primes the proof of Theorem~\ref{spmain} uses only the descent. Suppose henceforth that $11\le p\le157$, $2\mid PQ$ and $U_p$ is a square. The valuation argument of Lemma~\ref{norm} and the congruences preceding \eqref{first} do not use \eqref{H}. In particular $2\mid Q$ implies $8\mid Q$. Label the three rows of the table in Section~\ref{cyc} as follows.
\[
\begin{array}{clcc}
 \toprule
 \text{Case}&\text{Condition}&\eps&c^2\\
 \midrule
 \mathrm{a}&2\mid P,\ Q\equiv3\pmod4&0&1\\
 \mathrm{b}&2\mid P,\ Q\equiv1\pmod4&1&1\\
 \mathrm{c}&8\mid Q&0&\prod_{i\in I}R_i\\
 \bottomrule
\end{array}
\]
Here $c$ is the residue parameter in \eqref{start}, now taken simultaneously at all dyadic places. Write
\[
 R=\OK/2\OK=\prod_{v\mid2}\kappa_v,\qquad R_i=\bar r_i,\quad a_i=\bar\alpha_i=R_i^{-1}.
\]
All dyadic completions are unramified and $\varphi=\sigma_2$ induces squaring on every $\kappa_v$. Thus \eqref{q} defines $\qr$ componentwise, after removing an even power of $2$ at each place when necessary. In particular $\qr(b_i)=0$ in all three cases. We give the finite tests used below together with the data needed to reproduce them.

\smallskip\noindent
\emph{Unit classes.}
Take the least positive primitive root $g$ modulo $p$. For $a=g^j$, $0\le j<n$, use the circular units
\[
 \eta_a=\frac{u_{ga}}{u_a}
       =\frac{\zeta^{ga}-\zeta^{-ga}}{\zeta^a-\zeta^{-a}} .
\]
For each of the $33$ primes the following two tests hold over $\F_2$.
\begin{enumerate}
\item[\rm (U1)] The $n$ columns $(\qr(\eta_a),s(\eta_a))$ in $R\oplus\F_2^n$ are independent.
\item[\rm (U2)] Their span contains no $(0,s)$ with $s$ the indicator of a nonempty initial or final interval of $1,\ldots,n$, including the whole interval.
\end{enumerate}
By (U1) the $\eta_a$ give a basis of $E/E^2$. Thus $E=CE^2$ in the notation of Section~\ref{field}, and $h_K=[E:C]$ is odd by \eqref{index}. Every element with even finite valuations is a unit times a square, since the ideal whose square is its principal ideal must be principal. Apply this to $b_1$. The negative signs of $P^2b_1$ form an initial or final interval by \eqref{order}. Since $\qr(b_1)=0$, (U2) forces $s(b_1)=0$ and (U1) makes its class trivial. Conjugating gives \eqref{first} for all $i$. In particular $T\in 2\mathcal E(K)$.

Here and in the remaining tests the ring operations can be performed in the basis $R_1,\ldots,R_n$. Indeed $\zeta,\ldots,\zeta^{p-1}$ form an integral basis of $\Q(\zeta)$, so adding conjugate pairs gives a basis of $\OK$. We use
\[
 R_0=0,\qquad 1=\sum_{i=1}^n R_i,\qquad R_iR_j=R_{i+j}+R_{i-j}.
\]
The sign of $\sigma_h(\eta_a)$ is the sign of the ratio of the sines with arguments $2\pi gah/p$ and $2\pi ah/p$. To compute \eqref{q} in the full cyclotomic ring, use $(z-z^{-1})^2-(z^2-z^{-2})=2(z^{-2}-1)$ with $z=\zeta^{ga},\zeta^a$. This gives
\begin{equation}\label{Cunit}
 \qr(\eta_a)=(1+\bar\zeta^{\,2ga})^{-1}+(1+\bar\zeta^{\,2a})^{-1}.
\end{equation}
One may compute in $\F_2[Z]/(\Phi_p)$ using $(1+z)^{-1}=\sum_{1\le j<p,\ j\ {\rm odd}}z^j$ for $z$ a nontrivial power of $\bar\zeta$. Pairing opposite exponents in the sum gives the $R_i$ coordinates.

\smallskip\noindent
\emph{Global restrictions on the three classes.}
Fix a triple $I$ and put $D_i=(e_i,0)$. Write $\kappa_i(S)$ for the class of $X(S)-e_i$ modulo squares, with $\kappa_i(O)=1$ and $\kappa_i(D_i)$ the class of $\prod_{j\ne i}(e_i-e_j)$. These maps are homomorphisms over $K$ and its completions. Indeed, evaluating the intersection of a line with the cubic at $X=e_i$ gives a square product for three collinear points. For a line through $D_i$, cancel $X-e_i$ first, which gives the stated value there. A vertical line gives equal classes for opposite points. The common kernel is the subgroup of doubles by \cite[Theorem~2.1]{BZ}.

The valuation argument at the start of Lemma~\ref{recover} and the convention at the $D_i$ show that each coordinate has even valuations away from $\pp$. Consequently its global class is generated by the $\eta_a$ and $-\varpi$. We have $\qr(-\varpi)=0$ since $-\varpi=r_{1/2}^2-4$. Put
\[
 M_i=\{h:\sigma_h(e_i)=\min_{j\in I}\sigma_h(e_j)\}.
\]
At each $h\in M_i$ the $i$th class is positive, also for the points $D_j$ and $O$. Let $W_i\subset R\oplus\F_2^{M_i}$ be spanned by the $n+1$ columns
\begin{equation}\label{Ccolumns}
 \bigl(\qr(\eta_a),s(\eta_a)|_{M_i}\bigr)\quad(0\le j<n,\ a=g^j),
 \qquad (0,\one_{M_i}).
\end{equation}
The last column represents $-\varpi$. Define
\[
 \mathcal R(z)=\bigl((z_i,0)+W_i\bigr)_{i\in I},\qquad
 B(S)=\bigl(\qr(\kappa_i(S))\bigr)_{i\in I}.
\]
Thus $\mathcal R(B(S))=0$ for every $S\in\mathcal E(K)$. Our first test on $I$ is that \eqref{Ccolumns} has rank $n+1$ for each $i$. It follows that
\begin{equation}\label{Cglobal}
 S\in\mathcal E(K),\quad B(S)=0\quad\Longrightarrow\quad S\in2\mathcal E(K).
\end{equation}
Indeed the class in each coordinate has a representation in the indicated generators with image $(0,0)$, so every exponent is even. In particular, if $S$ has positive depth at all dyadic primes then $B(S)=0$ by the local congruence in the proof of Lemma~\ref{recover}.

\smallskip\noindent
\emph{Comparing the local choices.}
For two distinct $j\in I$ take the columns $V_j=B(D_j)$. Their components for $i\ne j$ are
\[
 (V_j)_i=\begin{cases}
 a_j/(a_i+a_j)&\eps=0,\\
 a_i/(a_i+a_j)&\eps=1 ,
 \end{cases}
\]
by \eqref{q}, and the $j$th component is the sum of the other two. In case c use one more column. With $\beta_i=1/r_{i/2}$, the point $T_0=(0,\prod_{i\in I}\beta_i)$ has a global half $H_0$ since $\beta_i^2=-e_i$. Choose the three square roots in \eqref{halving} to be $-\beta_i$. Put $Z=B(H_0)$. Then
\begin{equation}\label{Cref}
 Z_i=\sum_{j\ne i}\qr(\beta_i+\beta_j),\qquad
 \qr(\beta_i+\beta_j)=\frac{a_i^2+a_j^2+\sqrt{a_ia_j}}{a_i+a_j}.
\end{equation}
This follows by expanding \eqref{q} and using $\qr(\beta_i)=a_i$. The square root in $R$ is unique.

Let $\mathcal V$ consist of the two $V_j$ and, in case c, also $Z$. A coefficient which independently takes the values $0$ or $1$ at the dyadic places is an element of
\[
 R^{\varphi=1}=\{b\in R:b^2=b\}.
\]
If there are $t$ dyadic places, a basis $b'_1,\ldots,b'_t$ is given by the sums of the $R_i$ over the orbits of $i\mapsto[2i]_p$. Indeed squaring permutes this basis of $R$, and the orbit sums add to $1$. We do not require an individual orbit sum to select a single place. Our second test is that the columns
\begin{equation}\label{Csync}
 \mathcal R(b'_\ell V)\qquad(1\le\ell<t,\ V\in\mathcal V)
\end{equation}
are independent. Denote their span by $W$. Since $\mathcal R(V)=0$ for every $V\in\mathcal V$, this is also the span obtained by allowing $\ell=t$. Moreover
\[
 \mathcal R\Bigl(\sum_{V\in\mathcal V}d_V V\Bigr)=0,\quad
 d_V\in R^{\varphi=1}\quad\Longrightarrow\quad d_V\in\F_2\text{ for all }V .
\]
Indeed, expand each $d_V$ in the orbit sums and subtract its last coefficient times $1$. Independence forces the remaining coefficients to vanish.

\smallskip\noindent
\emph{Reaching depth one.}
We explain why the two rank tests suffice to descend. All statements about the depth of a local point refer to the place in question. Given a local point of depth $m\ge2$ which is divisible by two locally, the sign choice in the proof of Proposition~\ref{iteration} gives a local half of depth $m-1$ with the same $c$. Indeed, the square roots exist locally, and $2$ is unramified. All other local halves differ by local $2$-torsion.

In cases a and b start with $T$, of depth $v_2(P)$ at every dyadic place. By \eqref{Cglobal} a global half exists. If the depth is at least two, compare this half with the local halves just chosen. The chosen local halves have positive depth and hence trivial dyadic classes. Thus the $B$-value of the global half is a combination of the two $V_j$ with coefficients in $R^{\varphi=1}$. Its image under $\mathcal R$ vanishes. By \eqref{Csync} the two coefficients are constant across the places. Subtract the same global $2$-torsion point everywhere to obtain a global point of depth one less, and repeat.

In case c let $k=v_2(Q)\ge3$. The proof of Lemma~\ref{move} gives signs $\delta_v=\pm1$ such that
\[
 D_v=T-\delta_v T_0\quad\text{has depth }m=k-1,\qquad
 T-T_0=D_v-2d_vT_0,\qquad d_v=(1-\delta_v)/2 .
\]
Here $c^2=\prod_{i\in I}R_i$ componentwise. Since $T$ and $T_0$ are doubles, take a global half of $T-T_0$. Locally it is a half $D'_v$ of $D_v$ of depth $m-1$, minus $d_vT_0$, up to $2$-torsion. Both $B(T_0)$ and the local classes of $D^\prime_v$ vanish, so the torsion coefficients are constant by \eqref{Csync}. Subtracting this torsion gives a global point locally equal to $D'_v-d_vT_0$, with $B$-value zero. Call this point $S'$ and take $H\in\mathcal E(K)$ with $2H=S'$ by \eqref{Cglobal}. Since $2H_0=T_0$, at each dyadic place
\[
 2(H+d_vH_0)=S'+d_vT_0=D'_v.
\]
Thus $D'_v$ has a local half, and $H$ differs from any such half by $-d_vH_0$ up to $2$-torsion. If $m\ge3$, choose the local halves of depth $m-2$. Now \eqref{Csync} applied also to $Z$ makes all corrections constant. Removing them gives a global point of depth $m-2$ at every place, and the preceding iteration applies. If $m=2$, $D'_v$ already has depth one and we retain the possible correction $-d_vH_0$ in the final test.

\newpage\noindent
\emph{The final test.}
In every case we have local points of depth one with the specified $c$. There is a global point which locally is a half of these points up to the allowed corrections. In cases a and b, and after removing constant corrections in case c, this follows by applying \eqref{Cglobal} once more at depth one. Equations \eqref{AS}, \eqref{wi} and \eqref{Bi} apply in each residue field. Their local proofs require only local halves. Solve the first two equations $L_i^2+L_i=c^2(a_j+a_k)$ over $R$ by binary elimination and set the third $L_i$ by $\sum_i L_i=1$. Failure of solvability excludes the case. Otherwise use any solution to compute
\begin{equation}\label{Clast}
 w_i=L_jL_k/c^2,\qquad z=w_i+a_i,\qquad
 B_i=(1+L_i)z/w_i+\eps(1+L_i)^2 .
\end{equation}
Since $a_j+a_k\ne0$ in each residue field, \eqref{AS} shows that $L_i$ avoids $0$ and $1$ in every component. Thus $w_i$ is a unit in $R$, and $z$ is independent of $i$ by \eqref{AS}. All local solutions arise by sign changes as in Proposition~\ref{ASprop}. They therefore give halves differing by local $2$-torsion. Together with the possible $H_0$ correction this implies the necessary condition
\begin{equation}\label{Cterminal}
 \mathcal R\bigl((B_i)_{i\in I}\bigr)\in W .
\end{equation}
Thus a single solution in $R$ suffices, even when the signs at different places vary independently.

\smallskip\noindent
\emph{Finite verification.}
Use $I=\{1,2,4\}$ in $94$ of the $99$ rows. The complete list of exceptions is
\[
 \begin{array}{ccc}
 \toprule
 p&\text{Case}&I\\
 \midrule
 11&\mathrm c&\{1,2,3\}\\
 17&\mathrm a&\{1,2,5\}\\
 29&\mathrm a,\mathrm c&\{1,2,5\}\\
 29&\mathrm b&\{1,6,9\}\\
 \bottomrule
 \end{array}
\]
For each prime, (U1) and (U2) hold. To check (U2), append each of the $2n$ interval vectors in turn and check that the rank increases by one. In every row the three ranks in \eqref{Ccolumns} are $n+1$ and the rank in \eqref{Csync} is $(t-1)|\mathcal V|$. The equations \eqref{AS} fail precisely in case c for
\[
 p=17,31,43,73,89,97,109,113,127,137,151,157 .
\]
In each of the other $87$ rows the rank of \eqref{Csync} increases by one when the vector on the left of \eqref{Cterminal} is appended. For these computations a quotient vector is represented by the remainder after binary elimination against \eqref{Ccolumns} separately in each coordinate.

For example, at $p=127$ there are nine dyadic primes. In cases a and b the rank in \eqref{Csync} increases from $16$ to $17$ upon adjoining the vector in \eqref{Cterminal}. In case c it is $24$ and \eqref{AS} already fails. At $p=29,113$ the dyadic components of the columns in (U1) alone have rank $n-3$, so retaining the signs is essential. At $p=163$ even the combined rank in (U1) is $79$ out of $81$. Proposition~\ref{Cineq} applies starting at this prime.

\begin{proof}[Conclusion of the proof of Theorem~\ref{spmain}]
The tests exclude a square for $11\le p\le157$. For $p\ge163$ and a nondegenerate pair, Proposition~\ref{Cpositive} supplies a prime of odd valuation in $U_p$, by \eqref{Crads}. Section~\ref{Cram} treats the degenerate cases. For the polynomial assertion with $p\ge11$, apply Lemmas~\ref{degrees}, \ref{bridge} and~\ref{parity} as in Section~\ref{close}. Propositions~\ref{quartic} and~\ref{seven} supply the two smaller primes as in Corollary~\ref{allsmall}.
\end{proof}

\begin{remark}
In \texttt{checks/appendix\_c/}, the file \texttt{elliptic.csv} lists all $99$ rows. The program \texttt{polynomial\_basis.py} checks the ranks in the power basis of $\bar r_1$ by adjoining \eqref{Ccolumns} to the local corrections before taking quotients. The programs \texttt{profile\_check.py} and \texttt{spectral\_check.py} verify the two corrections in Section~\ref{Cinput}, the rational bounds and the integer search. The program \texttt{crosscheck.py} checks the formulas modulo $4$ and repeats the search on a larger range using \eqref{rec}.
\end{remark}

\clearpage
\section*{Use of generative AI}
The author formulated the research problem and directed the investigation. ChatGPT (OpenAI) was used extensively in developing the mathematical arguments, constructing the proofs of the main theorems, exploring alternative approaches, and preparing the manuscript and supplementary computational materials.

The author has examined and understood parts of the arguments, but a complete independent verification of all proofs remains outstanding. Critical examination by the mathematical community is welcome.

\end{document}